\documentclass[11pt,twoside,letterpaper]{article}
\usepackage[letterpaper,hmargin=1.08in,vmargin=1.05in,headheight=15pt,headsep=17pt,footskip=26pt]{geometry}
\usepackage{amsmath,amsthm,array}
\usepackage{newtxtext,newtxmath}
\usepackage{booktabs,microtype,fancyhdr,tikz,enumitem,needspace}
\usepackage[hidelinks,bookmarksnumbered,unicode]{hyperref}
\hypersetup{pdftitle={The Missing Logarithm},pdfauthor={Justin Candler},pdfsubject={Sharp asymptotics for the cost of splitting forecast laws}}
\definecolor{ink}{HTML}{222222}
\definecolor{sea}{HTML}{153F66}
\definecolor{clay}{HTML}{923D25}
\definecolor{mist}{HTML}{D6D9DD}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt}
\renewcommand\sectionmark[1]{\markboth{#1}{}}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-3.3ex plus -.5ex minus -.2ex}{1.35ex plus .2ex}{\normalfont\Large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-2.5ex plus -.4ex minus -.15ex}{1ex plus .2ex}{\normalfont\large\bfseries}}
\newcommand{\startappendices}{\clearpage\appendix
\def\sectionmark##1{\markboth{Appendix \thesection.\enspace ##1}{}}
\def\app@section{Appendix \thesection.\enspace}
\def\app@subsection{\thesubsection\quad}
\def\@seccntformat##1{\csname app@##1\endcsname}}
\makeatother
\newcommand{\topic}[1]{\par\medskip\noindent\textit{#1}\enspace}
\renewcommand{\proof}{\par\needspace{3\baselineskip}\smallskip\noindent\textit{Proof.}\enspace}
\newcommand{\done}{\unskip\nobreak\hfill\hbox{\ensuremath{\square}}\par\smallskip}
\providecommand{\TV}{\operatorname{TV}}
\providecommand{\spn}{\operatorname{sp}}
\providecommand{\pos}[1]{[#1]_+}
\providecommand{\EE}{\mathcal E}
\providecommand{\RR}{\mathcal R}

\providecommand{\e}{\mathrm e}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newcommand{\entry}[2]{\par\vspace{2pt}\noindent\hyperref[#1]{\makebox[2.1em][l]{\ref*{#1}}#2}\nobreak\dotfill\makebox[1.6em][r]{\pageref{#1}}\par}
\newcommand{\gloss}[1]{\noindent\hspace*{2.1em}{\small\itshape #1}\par\smallskip}
\newcommand{\guide}[1]{\par\noindent\textit{#1}\par\medskip}
\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 1pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 1pt}
\thispagestyle{empty}
\pdfbookmark[0]{The Missing Logarithm}{title}
\vspace*{.39in}
\begin{center}
{\fontsize{31}{38}\selectfont The Missing Logarithm\par}
\vspace{10pt}
{\fontsize{16}{21}\selectfont Sharp asymptotics for the cost of splitting forecast laws\par}
\vspace{30pt}
{\large\scshape Justin Candler\par}
\smallskip
Nous Enterprises LLC\par
\medskip
{\small December 29, 2026\par}
\end{center}
\vspace{23pt}
\begin{center}\textbf{Abstract}\end{center}
\begin{list}{}{\setlength\leftmargin{.33in}\setlength\rightmargin{.33in}\setlength\listparindent{1.25em}}\item[]
A forecast specifies both a loss today and a distribution over future states.
How much can a fixed policy appear to cost if an evaluator takes the worst
loss from one forecast and the worst continuation from another?
We study the largest ratio $D_3(T)$ between the split and shared evaluations
over $T$ dates, with at most three states and shared cost at least one.
Losses lie in $[0,1]$. The total variation diameters within a menu and
across a date are at most $1/4$ and $1/2$, respectively.

For unrestricted time-varying menus we prove
\[
 D_3(T)=g(T)+Q(g(T))+O\!\left(\frac{\ln\ln T}{\ln T}\right),
 \qquad g(T)=c(\ln T-\ln\ln T),
\]
where $c=0.828922\ldots$ and $Q$ is an explicit continuous periodic
function. The second logarithm measures the time required to accumulate
one unit of shared cost. The integer number of repetitions of a
three-date cycle leaves a further oscillation of amplitude
$0.03144\ldots$. We determine its least period and its unique maximum
and minimum modulo that period.

A comparison over finite intervals proves the second-order bound.
For the sharper expansion we locate an exact repeated block in a
near-maximizing schedule and bound the sequences on both sides of it.
We also determine how far the shared-cost floor can fall before the
second-order estimate fails.
\end{list}
\medskip
\begin{list}{}{\setlength\leftmargin{.33in}\setlength\rightmargin{.33in}}\item[]
\end{list}
\clearpage
\thispagestyle{plain}
\pdfbookmark[0]{Contents}{contents}
\begin{center}{\LARGE\bfseries Contents}\end{center}
\medskip
\noindent{\large\bfseries Main text}\par\smallskip
\entry{sec:intro}{Introduction}
\entry{sec:model}{Model and principal results}
\entry{sec:blocks}{A three-date cycle}
\entry{sec:order}{Why a logarithm is lost}
\entry{sec:family}{Schedules that attain the periodic profile}
\entry{sec:env}{Closure under composition}
\entry{sec:cut}{An upper bound uniform in both ends}
\entry{sec:price}{From excess to a fixed horizon}
\entry{sec:ext}{Extrema and least period}
\entry{sec:floors}{The critical floor and exact saturation}
\entry{sec:closing}{Interpretation and limitations}
\medskip
\noindent\hyperref[sec:refs]{References}\dotfill\makebox[1.6em][r]{\pageref{sec:refs}}\par
\vspace{17pt}
\noindent{\large\bfseries Appendices}\par\smallskip
\entry{sec:invariant}{Controlling a record increase}
\gloss{How a moving reference state can be removed from the estimates.}
\entry{sec:shadow}{A signed comparison over a finite window}
\gloss{Why an entire window costs only one exponential allowance.}
\entry{sec:eight}{Locating an exact repeated block}
\gloss{How the unrestricted search leads to a long run of the same three dates.}
\entry{sec:support}{Bounding the two ends of a schedule}
\gloss{Why the same inequalities control preparation and terminal evaluation.}
\entry{sec:witness}{Finite certificates and boundary cases}
\gloss{How to read a transition, check the tails and reproduce the arithmetic.}
\vspace{14pt}
\noindent\textit{Reading guide.}\enspace
Sections~\ref{sec:intro}--\ref{sec:order} give a self-contained account of the
mechanism, with the technical estimates proved in Appendices~A and~B.
Figure~\ref{fig:profiles13} and Section~\ref{sec:ext} describe the oscillation.
To check why no other schedule does better, follow the upper bound in
Section~\ref{sec:cut} through Appendices~C--E.
\clearpage

\setlength{\abovedisplayshortskip}{4pt}
\setlength{\belowdisplayshortskip}{4pt}
\setlength{\textfloatsep}{13pt plus 1pt minus 2pt}
\setlength{\intextsep}{12pt plus 1pt minus 2pt}
\setlength{\floatsep}{10pt}
\setlength{\abovecaptionskip}{6pt}
\setlength{\belowcaptionskip}{3pt}

\section{Introduction}\label{sec:intro}
A policy has already been chosen. Its evaluator has several forecasts, each
of which couples a current loss to probabilities for the next state.
One way to value the policy is to ask which forecast gives the greatest
total loss. A second way is to take the largest current loss and then
add the largest expected future loss. The two calculations use the same
data. The second calculation may charge the policy for a combination
that no forecast permits.

\subsection{A discrepancy in two dates}
Call the states H and L. With one date remaining, the loss is one at H
and zero at L. Both evaluations therefore give the vector $(1,0)$.
One date earlier, offer the following two forecasts at either state.
The continuation column is the probability of H multiplied by its
remaining cost of one.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Forecast & Current loss & Probability of H & Continuation & Total\\
\midrule
A & $3/4$ & $1/4$ & $1/4$ & $1$\\
B & $1$ & $0$ & $0$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
The shared evaluation is one under either forecast. The split evaluation
takes the loss from B and the continuation from A, giving $1+1/4=1.25$.
The forecast rows are only $1/4$ apart in total variation. At the last
date one can take every transition to L. Thus this example respects
both restrictions on probabilities used below.

The discrepancy can recur. With many dates remaining, the continuation
column itself contains discrepancies inherited from later dates. We ask
how large the ratio of the two evaluations can become if the number of
states stays small. Because a large ratio can be cheap to create when
both costs are tiny, we first require the shared evaluation to reach one.
Section~\ref{sec:floors} explains exactly where this restriction matters.

\subsection{The two scales of the answer}
The most useful construction has three states. One serves as a
zero-cost reference. In the other two, a sequence of three updates
increases the ratio by an asymptotically constant amount while multiplying
the shared cost by about $0.0713$. Call the three updates a \emph{turn}.
After $k$ turns the ratio grows like $k\Gamma$, but the shared cost is
only of order $\exp(-k\ell)$, for constants $\Gamma,\ell>0$.

There is a time cost to using this observation. A block with $k$ turns
takes about $3k$ dates. Repeating it throughout a horizon of length $T$
produces shared cost of order $(T/k)\exp(-k\ell)$. To reach one unit we
must therefore balance
\[
              k\ell+\ln k=\ln T+O(1).
\]
Substituting $k\asymp\ln T$ in the smaller term explains the subtraction
of $\ln\ln T$. Why should this balance constrain other schedules?
An unrestricted evaluator need never reset, can change the
reference state and can take advantage of several small increases within
one block. Section~\ref{sec:order} shows why these possibilities leave
the order of the answer unchanged.

There is still a question of timing. The balancing equation has a real
solution, whereas the number of complete turns is an integer. Inserting
a single additional date can improve the result. Its effect depends on
where it is placed. We find all the changes that contribute to the
limiting optimum. They reduce the discrepancy between consecutive turns
but leave a measurable oscillation. In particular, subtracting the two
logarithmic terms does not produce a convergent sequence.

\subsection{Prior work and scope}
Gorissen and den Hertog \cite{gorissen} study robust inequalities
involving sums of maxima. Bertsimas et al.\ \cite{coupling} quantify
the benefit of coupling uncertainty across constraints. Robust
Markov models can also couple transition rows, as in Wiesemann,
Kuhn and Rustem \cite{wkr} and Goyal and Grand-Cl\'ement \cite{goyal}.
Here we separate loss and transition \emph{within} one state and
date and iterate the two resulting recursions for a fixed policy.

For one common diameter Candler \cite{first} obtains a double
logarithm at fixed state count. For the two diameters considered
here, Candler \cite[Sections 5--7 and 9]{two} gives the leading
coefficient, the three-date construction and a second-order bound
for blocks with an absorbing reference and common resets. The
equality graph appears in Candler \cite[Sections 10.1--10.2]{third}.

We extend the second-order estimate to unrestricted menus and
determine the remaining bounded term up to a uniform error tending
to zero. Both steps allow the least costly state to change at every date.

Sadov \cite{sadov} exhibits a decaying log-periodic correction
in discrete optimization. The oscillation here persists at order
one. Our finite support calculation is related to the invariant
polytope method of Guglielmi and Protasov \cite{guglielmi}.
The leading eigenvalue on the full state has multiplicity two,
so we must retain the term linear in the number of turns.

\section{Model and principal results}\label{sec:model}
Count updates by the number of dates remaining. Thus the recursion starts
at the end of the horizon and a new update adds an earlier date.
A \emph{schedule} specifies all the menus in this order.

Let $E$ be a nonempty set of at most three states. At update $n+1$ and
state $i$, the menu $\mathcal M_n(i)$ is a nonempty set of pairs
$(l,p)$ with loss $l\in[0,1]$ and probability row $p$ on $E$. Write $pv=\sum_jp_jv_j$,
$\spn(v)=\max_i v_i-\min_i v_i$, and
$\TV(p,q)=\tfrac12\sum_i|p_i-q_i|$. For rows on the same date assume
\begin{equation}\label{eq:caps}
 \TV(p,q)\le 1/4\quad\text{in the same menu},\qquad
 \TV(p,q)\le 1/2\quad\text{across all menus}.
\end{equation}
The policy has already been fixed. A member of a menu is an admissible forecast.
We impose no consistency condition on choices at different dates. Starting
from $J_0=S_0=0$, set
\begin{align}
 J_{n+1}(i)&=\max_{(l,p)\in\mathcal M_n(i)}(l+pJ_n),\label{eq:J}\\
 S_{n+1}(i)&=\max_{(l,q)\in\mathcal M_n(i)}l+
               \max_{(l,p)\in\mathcal M_n(i)}pS_n .\label{eq:S}
\end{align}
We can take compact menus. For arbitrary nonempty menus with suprema,
closure in the compact product of the loss interval and simplex preserves
every value and both caps by continuity. At each date and state retain a
maximizer in \eqref{eq:J} and one for each maximum in \eqref{eq:S}. Induction
preserves the whole finite trajectory. Three forecasts per menu therefore
suffice for this reduction.

For $0<j_0\le T$ define
\[
 D_3(T;j_0)=\sup_{\mathcal M,i:\, J_T(i)\ge j_0}
                 \frac{S_T(i)}{J_T(i)},\qquad D_3(T)=D_3(T;1).
\]
The supremum includes every allowed state set. To test a proposed ratio
$R\ge1$, charge $R$ per unit of shared cost. The excess $S-RJ$ measures
how far a particular observation beats that price. Define its best
positive rate per date by

\begin{equation}\label{eq:A}
 A_3(R)=\sup_{T\ge1,\,\mathcal M,\,i}
       \frac{\pos{S_T(i)-RJ_T(i)}}{T}.
\end{equation}
Here and below horizons are integers, the brackets mean positive part, and
all logarithms are natural. The excess problem has no floor on $J$.
Since $0\le J_n\le S_n\le n$ by induction, these suprema are finite.
Define
\begin{equation}\label{eq:coef}
 \sigma=\frac{5+\sqrt{17}}{128},\quad
 \ell=\ln(1/\sigma),\quad \Gamma=\frac{153-\sqrt{17}}{68},\quad
 c=\Gamma/\ell,\qquad g(t)=c(\ln t-\ln\ln t)\quad(t>1).
\end{equation}

Write $\lambda=3/\Gamma$, $t_0=\exp(-R/c)$ and
$\EE(R)=R\e^{R/c} A_3(R)$. Here $\lambda$ counts the dates per
unit of ratio gained by repeated turns. The scale $t_0$ measures
the shared cost of a block that just reaches price $R$.
\subsection{The second logarithm}

\begin{theorem}[Second-order law]\label{th:main}
Under \eqref{eq:caps}--\eqref{eq:S}, as the respective arguments tend to infinity,
\begin{equation}\label{eq:order}
 A_3(R)=\Theta\!\left(\frac{\e^{-R/c}}{R}\right),\qquad
 D_3(T)=g(T)+O(1).
\end{equation}
The estimates hold for unrestricted time-varying menus. In particular
$c\ln T-D_3(T)\to+\infty$.
\end{theorem}

The factor $1/R$ is essential. An upper bound on a single increase
of the excess gives only $A_3(R)=O(t_0)$. The extra factor comes from
bounding the sum of all increases over an interval of length $\lfloor R\rfloor$.

\topic{Reading the order estimate.}
For $J_T(i)\ge1$ the inequality $S_T(i)-RJ_T(i)\le T A_3(R)$
bounds the ratio by $R+T A_3(R)$. The useful price makes the
last term bounded. With $A_3(R)$ of order $\e^{-R/c}/R$, this
means $R/c+\ln R=\ln T+O(1)$. The extra $\ln R$ is exactly the
term that a bound on individual dates would miss.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Interpretation\\\midrule
$J,S$ & Shared and split costs for the same policy\\
$T,j_0$ & Available dates and minimum required shared cost\\
$R,A_3(R)$ & Price per unit of shared cost and best excess per date\\
$\sigma,\Gamma$ & Asymptotic shared multiplier and ratio gain per turn\\
$P,Q$ & Corrections for normalized excess and for the cost ratio\\
\bottomrule
\end{tabular}
\end{center}
\needspace{17\baselineskip}
\subsection{What remains after centering}
A \emph{phase} is the argument of a periodic function reduced modulo its
period. To describe the two phases here, first price a block at $R$.
A block with shared cost $j$ and split cost $s$ contributes a line
$s-Rj$. The upper envelope of suitably rescaled lines gives the function
$F$ below. The first profile $P$ describes the excess. The second, $Q$,
converts that excess into a ratio by choosing a price at which the
available blocks can meet the shared-cost floor.

\begin{theorem}[Exact periodic remainders]\label{th:profiles}
Set $a=7/216+11\sqrt{17}/1224$ and $b=(571+19\sqrt{17})/136$.
Let $F$ be the positive piecewise affine function defined in
Section~\ref{sec:family} by Table~\ref{tab:lines13} and the rule
$F(t+\Gamma)=F(t)/\sigma$. Define
\begin{equation}\label{eq:pq}
 P(z)=\frac a\lambda \e^{z/c} F(b-z),\qquad
 Q(y)=\min_{x\in\mathrm R}
 \left\{x-y+\frac1c\e^{(y-x)/c}P(x)\right\}.
\end{equation}
Then, as the respective arguments tend to infinity,
\begin{align}
 \EE(R)&=P(R)+O\left(\frac{\ln R}{R}\right),
 \label{eq:excessrate}\\
 D_3(T)&=g(T)+Q(g(T))
       +O\left(\frac{\ln\ln T}{\ln T}\right).
 \label{eq:ratiorate}
\end{align}
The constants are uniform in the phase. Both profiles are continuous
with least positive period $\Gamma$. Each has eleven smooth arcs
and unique maximizing and minimizing phases modulo $\Gamma$.
\end{theorem}

The period refers to $R$ and $g(T)$, respectively. In particular
$g(\lfloor dT\rfloor)-g(T)\to c\ln d$ for fixed $d>0$.
Theorem~\ref{th:trough13} gives the extreme values. Figure~\ref{fig:profiles13}
shows why one should distinguish a high excess from a high ratio.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=11.6cm,y=1cm,font=\small]
\draw[mist] (0,0.0) -- (1,0.0); \node[left] at (0,0.0) {4.70};
\draw[mist] (0,0.6818181818181802) -- (1,0.6818181818181802); \node[left] at (0,0.6818181818181802) {4.75};
\draw[mist] (0,1.3636363636363604) -- (1,1.3636363636363604); \node[left] at (0,1.3636363636363604) {4.80};
\draw[mist] (0,2.0454545454545525) -- (1,2.0454545454545525); \node[left] at (0,2.0454545454545525) {4.85};
\draw[mist] (0,2.727272727272733) -- (1,2.727272727272733); \node[left] at (0,2.727272727272733) {4.90};
\node[below] at (0,-.05) {0};
\node[below] at (0.25,-.05) {0.25};
\node[below] at (0.5,-.05) {0.5};
\node[below] at (0.75,-.05) {0.75};
\node[below] at (1,-.05) {1};
\draw[ink] (0,0)--(1,0);
\node[anchor=south west,text=ink] at (0,3.12) {$P(z)$};
\draw[sea,very thick,line join=round] (0.0000000,1.3630943)--(0.0020000,1.3687337)--(0.0040000,1.3725967)--(0.0060000,1.3746643)--(0.0080000,1.3749175)--(0.0100000,1.3733369)--(0.0120000,1.3699031)--(0.0140000,1.3645966)--(0.0160000,1.3573975)--(0.0180000,1.3482860)--(0.0200000,1.3372420)--(0.0220000,1.3242453)--(0.0240000,1.3092756)--(0.0260000,1.2923123)--(0.0280000,1.2733347)--(0.0300000,1.2523219)--(0.0320000,1.2292529)--(0.0340000,1.2041066)--(0.0360000,1.1768615)--(0.0380000,1.1474961)--(0.0400000,1.1159889)--(0.0420000,1.0823177)--(0.0440000,1.0464608)--(0.0460000,1.0083957)--(0.0480000,0.9681002)--(0.0500000,0.9255517)--(0.0520000,0.8807275)--(0.0525126,0.8688703)--(0.0540000,0.9096511)--(0.0560000,0.9634037)--(0.0580000,1.0159024)--(0.0600000,1.0671322)--(0.0620000,1.1170784)--(0.0640000,1.1657258)--(0.0660000,1.2130593)--(0.0680000,1.2590636)--(0.0700000,1.3037233)--(0.0720000,1.3470229)--(0.0740000,1.3889467)--(0.0760000,1.4294789)--(0.0780000,1.4686036)--(0.0800000,1.5063048)--(0.0820000,1.5425663)--(0.0840000,1.5773718)--(0.0860000,1.6107048)--(0.0880000,1.6425487)--(0.0900000,1.6728870)--(0.0920000,1.7017026)--(0.0940000,1.7289786)--(0.0960000,1.7546980)--(0.0980000,1.7788434)--(0.1000000,1.8013975)--(0.1020000,1.8223428)--(0.1040000,1.8416614)--(0.1060000,1.8593358)--(0.1080000,1.8753478)--(0.1100000,1.8896793)--(0.1120000,1.9023122)--(0.1140000,1.9132281)--(0.1160000,1.9224083)--(0.1180000,1.9298342)--(0.1200000,1.9354870)--(0.1220000,1.9393476)--(0.1240000,1.9413969)--(0.1260000,1.9416157)--(0.1280000,1.9399844)--(0.1300000,1.9364836)--(0.1320000,1.9310933)--(0.1340000,1.9237937)--(0.1360000,1.9145648)--(0.1380000,1.9033863)--(0.1400000,1.8902377)--(0.1420000,1.8750986)--(0.1440000,1.8579483)--(0.1460000,1.8387657)--(0.1480000,1.8175300)--(0.1500000,1.7942199)--(0.1520000,1.7688140)--(0.1540000,1.7412907)--(0.1560000,1.7116285)--(0.1580000,1.6798052)--(0.1600000,1.6457990)--(0.1620000,1.6095876)--(0.1640000,1.5711485)--(0.1660000,1.5304592)--(0.1680000,1.4874970)--(0.1700000,1.4422388)--(0.1704728,1.4312015)--(0.1720000,1.4734256)--(0.1740000,1.5276186)--(0.1760000,1.5805464)--(0.1780000,1.6321941)--(0.1800000,1.6825467)--(0.1820000,1.7315890)--(0.1840000,1.7793057)--(0.1860000,1.8256815)--(0.1880000,1.8707007)--(0.1900000,1.9143476)--(0.1920000,1.9566066)--(0.1940000,1.9974616)--(0.1960000,2.0368967)--(0.1980000,2.0748955)--(0.2000000,2.1114419)--(0.2020000,2.1465192)--(0.2040000,2.1801111)--(0.2060000,2.2122007)--(0.2080000,2.2427711)--(0.2100000,2.2718055)--(0.2120000,2.2992866)--(0.2140000,2.3251972)--(0.2160000,2.3495199)--(0.2180000,2.3722372)--(0.2200000,2.3933313)--(0.2220000,2.4127844)--(0.2240000,2.4305785)--(0.2260000,2.4466956)--(0.2280000,2.4611174)--(0.2300000,2.4738254)--(0.2320000,2.4848011)--(0.2340000,2.4940258)--(0.2360000,2.5014806)--(0.2380000,2.5071465)--(0.2400000,2.5110044)--(0.2420000,2.5130350)--(0.2440000,2.5132187)--(0.2460000,2.5115360)--(0.2480000,2.5079672)--(0.2500000,2.5024921)--(0.2520000,2.4950909)--(0.2540000,2.4857432)--(0.2560000,2.4744285)--(0.2580000,2.4611265)--(0.2600000,2.4458162)--(0.2620000,2.4284768)--(0.2640000,2.4090872)--(0.2660000,2.3876263)--(0.2680000,2.3640726)--(0.2700000,2.3384045)--(0.2720000,2.3106003)--(0.2740000,2.2806381)--(0.2760000,2.2484958)--(0.2780000,2.2141512)--(0.2800000,2.1775818)--(0.2820000,2.1387651)--(0.2840000,2.0976782)--(0.2860000,2.0542982)--(0.2880000,2.0086020)--(0.2900000,1.9605662)--(0.2920000,1.9101674)--(0.2938415,1.8616525)--(0.2940000,1.8589915)--(0.2960000,1.8242244)--(0.2980000,1.7872390)--(0.3000000,1.7480128)--(0.3020000,1.7065230)--(0.3040000,1.6627468)--(0.3060000,1.6166611)--(0.3080000,1.5682428)--(0.3100000,1.5174683)--(0.3120000,1.4643141)--(0.3140000,1.4087564)--(0.3160000,1.3507712)--(0.3180000,1.2903345)--(0.3200000,1.2274217)--(0.3220000,1.1620084)--(0.3240000,1.0940699)--(0.3242251,1.0862634)--(0.3260000,1.1000287)--(0.3280000,1.1139701)--(0.3300000,1.1262304)--(0.3320000,1.1367914)--(0.3340000,1.1456348)--(0.3360000,1.1527422)--(0.3380000,1.1580948)--(0.3400000,1.1616738)--(0.3420000,1.1634605)--(0.3440000,1.1634356)--(0.3460000,1.1615799)--(0.3480000,1.1578740)--(0.3500000,1.1522984)--(0.3520000,1.1448334)--(0.3540000,1.1354591)--(0.3560000,1.1241555)--(0.3580000,1.1109025)--(0.3600000,1.0956796)--(0.3620000,1.0784665)--(0.3640000,1.0592424)--(0.3660000,1.0379865)--(0.3680000,1.0146778)--(0.3700000,0.9892953)--(0.3720000,0.9618176)--(0.3740000,0.9322231)--(0.3744450,0.9253480)--(0.3760000,0.9207062)--(0.3780000,0.9130595)--(0.3800000,0.9035081)--(0.3820000,0.8920320)--(0.3840000,0.8786111)--(0.3860000,0.8632251)--(0.3880000,0.8458536)--(0.3900000,0.8264761)--(0.3920000,0.8050716)--(0.3940000,0.7816194)--(0.3960000,0.7560982)--(0.3980000,0.7284870)--(0.4000000,0.6987641)--(0.4020000,0.6669081)--(0.4026484,0.6561187)--(0.4040000,0.6806639)--(0.4060000,0.7157858)--(0.4080000,0.7494628)--(0.4100000,0.7816785)--(0.4120000,0.8124166)--(0.4140000,0.8416605)--(0.4160000,0.8693935)--(0.4180000,0.8955987)--(0.4200000,0.9202593)--(0.4220000,0.9433582)--(0.4240000,0.9648780)--(0.4260000,0.9848014)--(0.4280000,1.0031109)--(0.4300000,1.0197889)--(0.4320000,1.0348175)--(0.4340000,1.0481788)--(0.4360000,1.0598547)--(0.4380000,1.0698271)--(0.4400000,1.0780774)--(0.4420000,1.0845873)--(0.4440000,1.0893380)--(0.4460000,1.0923107)--(0.4480000,1.0934865)--(0.4500000,1.0928462)--(0.4520000,1.0903706)--(0.4540000,1.0860402)--(0.4560000,1.0798354)--(0.4580000,1.0717366)--(0.4600000,1.0617239)--(0.4620000,1.0497771)--(0.4640000,1.0358761)--(0.4660000,1.0200005)--(0.4680000,1.0021299)--(0.4700000,0.9822434)--(0.4720000,0.9603203)--(0.4740000,0.9363395)--(0.4760000,0.9102799)--(0.4780000,0.8821201)--(0.4800000,0.8518386)--(0.4820000,0.8194137)--(0.4840000,0.7848235)--(0.4860000,0.7480461)--(0.4880000,0.7090592)--(0.4900000,0.6678405)--(0.4920000,0.6243673)--(0.4935325,0.5895171)--(0.4940000,0.6023536)--(0.4960000,0.6565062)--(0.4980000,0.7094177)--(0.5000000,0.7610733)--(0.5020000,0.8114583)--(0.5040000,0.8605578)--(0.5060000,0.9083568)--(0.5080000,0.9548400)--(0.5100000,0.9999923)--(0.5120000,1.0437983)--(0.5140000,1.0862423)--(0.5160000,1.1273088)--(0.5180000,1.1669819)--(0.5200000,1.2052458)--(0.5220000,1.2420843)--(0.5240000,1.2774815)--(0.5260000,1.3114208)--(0.5280000,1.3438860)--(0.5300000,1.3748603)--(0.5320000,1.4043272)--(0.5340000,1.4322698)--(0.5360000,1.4586711)--(0.5380000,1.4835141)--(0.5400000,1.5067813)--(0.5420000,1.5284556)--(0.5440000,1.5485193)--(0.5460000,1.5669547)--(0.5480000,1.5837442)--(0.5500000,1.5988696)--(0.5520000,1.6123130)--(0.5540000,1.6240560)--(0.5560000,1.6340803)--(0.5580000,1.6423673)--(0.5600000,1.6488985)--(0.5620000,1.6536548)--(0.5640000,1.6566174)--(0.5660000,1.6577671)--(0.5680000,1.6570847)--(0.5700000,1.6545506)--(0.5720000,1.6501453)--(0.5740000,1.6438491)--(0.5760000,1.6356420)--(0.5780000,1.6255039)--(0.5800000,1.6134148)--(0.5820000,1.5993540)--(0.5840000,1.5833012)--(0.5860000,1.5652356)--(0.5880000,1.5451364)--(0.5900000,1.5229824)--(0.5920000,1.4987526)--(0.5940000,1.4724255)--(0.5960000,1.4439795)--(0.5980000,1.4133931)--(0.6000000,1.3806443)--(0.6020000,1.3457111)--(0.6040000,1.3085712)--(0.6060000,1.2692022)--(0.6080000,1.2275817)--(0.6100000,1.1836868)--(0.6114927,1.1494300)--(0.6120000,1.1634759)--(0.6140000,1.2180725)--(0.6160000,1.2714169)--(0.6180000,1.3234944)--(0.6200000,1.3742899)--(0.6220000,1.4237885)--(0.6240000,1.4719750)--(0.6260000,1.5188342)--(0.6280000,1.5643505)--(0.6300000,1.6085084)--(0.6320000,1.6512924)--(0.6340000,1.6926866)--(0.6360000,1.7326750)--(0.6380000,1.7712417)--(0.6400000,1.8083704)--(0.6420000,1.8440449)--(0.6440000,1.8782486)--(0.6460000,1.9109651)--(0.6480000,1.9421775)--(0.6500000,1.9718691)--(0.6520000,2.0000228)--(0.6540000,2.0266216)--(0.6560000,2.0516482)--(0.6580000,2.0750851)--(0.6600000,2.0969148)--(0.6620000,2.1171197)--(0.6640000,2.1356819)--(0.6660000,2.1525835)--(0.6680000,2.1678063)--(0.6700000,2.1813321)--(0.6720000,2.1931425)--(0.6740000,2.2032189)--(0.6760000,2.2115427)--(0.6780000,2.2180949)--(0.6800000,2.2228567)--(0.6820000,2.2258087)--(0.6840000,2.2269318)--(0.6860000,2.2262065)--(0.6880000,2.2236132)--(0.6900000,2.2191320)--(0.6920000,2.2127432)--(0.6940000,2.2044265)--(0.6960000,2.1941618)--(0.6980000,2.1819286)--(0.7000000,2.1677064)--(0.7020000,2.1514745)--(0.7040000,2.1332119)--(0.7060000,2.1128976)--(0.7080000,2.0905105)--(0.7100000,2.0660290)--(0.7120000,2.0394317)--(0.7140000,2.0106968)--(0.7160000,1.9798025)--(0.7180000,1.9467266)--(0.7200000,1.9114469)--(0.7220000,1.8739410)--(0.7240000,1.8341863)--(0.7260000,1.7921601)--(0.7280000,1.7478394)--(0.7294529,1.7141899)--(0.7300000,1.7294646)--(0.7320000,1.7845088)--(0.7340000,1.8382898)--(0.7360000,1.8907925)--(0.7380000,1.9420019)--(0.7400000,1.9919028)--(0.7420000,2.0404800)--(0.7440000,2.0877180)--(0.7460000,2.1336012)--(0.7480000,2.1781140)--(0.7500000,2.2212406)--(0.7520000,2.2629651)--(0.7540000,2.3032714)--(0.7560000,2.3421432)--(0.7580000,2.3795644)--(0.7600000,2.4155183)--(0.7620000,2.4499885)--(0.7640000,2.4829581)--(0.7660000,2.5144104)--(0.7680000,2.5443283)--(0.7700000,2.5726948)--(0.7720000,2.5994924)--(0.7740000,2.6247039)--(0.7760000,2.6483116)--(0.7780000,2.6702979)--(0.7800000,2.6906450)--(0.7820000,2.7093347)--(0.7840000,2.7263491)--(0.7860000,2.7416699)--(0.7880000,2.7552785)--(0.7900000,2.7671566)--(0.7920000,2.7772852)--(0.7940000,2.7856457)--(0.7960000,2.7922190)--(0.7980000,2.7969858)--(0.8000000,2.7999269)--(0.8020000,2.8010229)--(0.8021788,2.8010304)--(0.8040000,2.8002540)--(0.8060000,2.7976006)--(0.8080000,2.7930426)--(0.8100000,2.7865599)--(0.8120000,2.7781324)--(0.8140000,2.7677395)--(0.8160000,2.7553607)--(0.8180000,2.7409753)--(0.8200000,2.7245624)--(0.8220000,2.7061008)--(0.8240000,2.6855693)--(0.8260000,2.6629465)--(0.8280000,2.6382109)--(0.8300000,2.6113407)--(0.8320000,2.5823140)--(0.8340000,2.5511087)--(0.8360000,2.5177025)--(0.8380000,2.4820730)--(0.8400000,2.4441975)--(0.8420000,2.4040534)--(0.8440000,2.3616175)--(0.8460000,2.3168669)--(0.8480000,2.2697780)--(0.8500000,2.2203275)--(0.8520000,2.1684916)--(0.8540000,2.1142465)--(0.8560000,2.0575680)--(0.8580000,1.9984320)--(0.8600000,1.9368139)--(0.8620000,1.8726892)--(0.8640000,1.8060330)--(0.8660000,1.7368204)--(0.8680000,1.6650260)--(0.8700000,1.5906245)--(0.8720000,1.5135903)--(0.8740000,1.4338976)--(0.8760000,1.3515204)--(0.8780000,1.2664325)--(0.8800000,1.1786075)--(0.8820000,1.0880187)--(0.8840000,0.9946394)--(0.8860000,0.8984426)--(0.8877363,0.8126227)--(0.8880000,0.8127951)--(0.8900000,0.8130820)--(0.8920000,0.8115514)--(0.8940000,0.8081838)--(0.8960000,0.8029599)--(0.8980000,0.7958601)--(0.9000000,0.7868647)--(0.9020000,0.7759538)--(0.9040000,0.7631073)--(0.9060000,0.7483052)--(0.9080000,0.7315269)--(0.9100000,0.7127521)--(0.9120000,0.6919600)--(0.9140000,0.6691297)--(0.9160000,0.6442403)--(0.9180000,0.6172707)--(0.9200000,0.5881994)--(0.9220000,0.5570049)--(0.9240000,0.5236656)--(0.9260000,0.4881597)--(0.9280000,0.4504651)--(0.9300000,0.4105596)--(0.9320000,0.3684209)--(0.9340000,0.3240264)--(0.9345523,0.3113652)--(0.9345523,0.3113652)--(0.9360000,0.3507238)--(0.9380000,0.4040397)--(0.9400000,0.4561127)--(0.9420000,0.5069280)--(0.9440000,0.5564710)--(0.9460000,0.6047266)--(0.9480000,0.6516799)--(0.9500000,0.6973158)--(0.9520000,0.7416188)--(0.9540000,0.7845738)--(0.9560000,0.8261651)--(0.9580000,0.8663770)--(0.9600000,0.9051939)--(0.9620000,0.9425997)--(0.9640000,0.9785786)--(0.9660000,1.0131142)--(0.9680000,1.0461903)--(0.9700000,1.0777905)--(0.9720000,1.1078981)--(0.9740000,1.1364966)--(0.9760000,1.1635691)--(0.9780000,1.1890986)--(0.9800000,1.2130680)--(0.9820000,1.2354601)--(0.9840000,1.2562574)--(0.9860000,1.2754426)--(0.9880000,1.2929978)--(0.9900000,1.3089053)--(0.9920000,1.3231472)--(0.9940000,1.3357053)--(0.9960000,1.3465615)--(0.9980000,1.3556973)--(1.0000000,1.3630943);
\fill[clay] (0.9345523,0.3113652) circle (1.8pt);
\fill[clay] (0.8021788,2.8010304) circle (1.8pt);
\end{tikzpicture}\par\smallskip
\begin{tikzpicture}[x=11.6cm,y=1cm,font=\small]
\draw[mist] (0,0.41666666666669444) -- (1,0.41666666666669444); \node[left] at (0,0.41666666666669444) {2.43};
\draw[mist] (0,1.2500000000000093) -- (1,1.2500000000000093); \node[left] at (0,1.2500000000000093) {2.44};
\draw[mist] (0,2.083333333333361) -- (1,2.083333333333361); \node[left] at (0,2.083333333333361) {2.45};
\draw[mist] (0,2.916666666666676) -- (1,2.916666666666676); \node[left] at (0,2.916666666666676) {2.46};
\node[below] at (0,-.05) {0};
\node[below] at (0.25,-.05) {0.25};
\node[below] at (0.5,-.05) {0.5};
\node[below] at (0.75,-.05) {0.75};
\node[below] at (1,-.05) {1};
\draw[ink] (0,0)--(1,0);
\node[anchor=south west,text=ink] at (0,3.12) {$Q(y)$};
\draw[sea,very thick,line join=round] (0.0000000,1.6568992)--(0.0020000,1.6662158)--(0.0040000,1.6775144)--(0.0060000,1.6908054)--(0.0080000,1.7060995)--(0.0100000,1.7234072)--(0.0120000,1.7427392)--(0.0140000,1.7641063)--(0.0160000,1.7875191)--(0.0180000,1.8129886)--(0.0200000,1.8405256)--(0.0220000,1.8701410)--(0.0240000,1.9018460)--(0.0260000,1.9356515)--(0.0280000,1.9715687)--(0.0300000,2.0096088)--(0.0320000,2.0497830)--(0.0340000,2.0921026)--(0.0360000,2.1365789)--(0.0380000,2.1832235)--(0.0400000,2.2320477)--(0.0420000,2.2830632)--(0.0440000,2.3362815)--(0.0460000,2.3917143)--(0.0480000,2.4493733)--(0.0500000,2.5092704)--(0.0520000,2.5714173)--(0.0540000,2.6358260)--(0.0560000,2.7025085)--(0.0579787,2.7707311)--(0.0579787,2.7707311)--(0.0580000,2.7698540)--(0.0600000,2.6881598)--(0.0620000,2.6079655)--(0.0640000,2.5292792)--(0.0660000,2.4521087)--(0.0680000,2.3764621)--(0.0700000,2.3023475)--(0.0720000,2.2297730)--(0.0740000,2.1587467)--(0.0760000,2.0892769)--(0.0780000,2.0213718)--(0.0800000,1.9550396)--(0.0820000,1.8902888)--(0.0840000,1.8271276)--(0.0860000,1.7655646)--(0.0880000,1.7056081)--(0.0900000,1.6472667)--(0.0920000,1.5905489)--(0.0940000,1.5354634)--(0.0960000,1.4820187)--(0.0980000,1.4302236)--(0.1000000,1.3800868)--(0.1020000,1.3316171)--(0.1040000,1.2848233)--(0.1060000,1.2397143)--(0.1080000,1.1962990)--(0.1100000,1.1545864)--(0.1120000,1.1145856)--(0.1140000,1.0763054)--(0.1160000,1.0397552)--(0.1180000,1.0049440)--(0.1200000,0.9718811)--(0.1220000,0.9405757)--(0.1240000,0.9110371)--(0.1260000,0.8832747)--(0.1280000,0.8572979)--(0.1300000,0.8331162)--(0.1320000,0.8107390)--(0.1340000,0.7901759)--(0.1360000,0.7714365)--(0.1380000,0.7545305)--(0.1400000,0.7394676)--(0.1420000,0.7262576)--(0.1440000,0.7149102)--(0.1460000,0.7054354)--(0.1480000,0.6978430)--(0.1500000,0.6921430)--(0.1520000,0.6883455)--(0.1540000,0.6864604)--(0.1560000,0.6864981)--(0.1565398,0.6868391)--(0.1580000,0.6554633)--(0.1600000,0.6139629)--(0.1620000,0.5741754)--(0.1640000,0.5361097)--(0.1660000,0.4997751)--(0.1680000,0.4651807)--(0.1700000,0.4323357)--(0.1720000,0.4012493)--(0.1740000,0.3719310)--(0.1760000,0.3443899)--(0.1780000,0.3186357)--(0.1800000,0.2946777)--(0.1820000,0.2725254)--(0.1840000,0.2521884)--(0.1860000,0.2336764)--(0.1880000,0.2169989)--(0.1900000,0.2021657)--(0.1920000,0.1891866)--(0.1940000,0.1780714)--(0.1960000,0.1688300)--(0.1980000,0.1614722)--(0.2000000,0.1560081)--(0.2020000,0.1524477)--(0.2040000,0.1508011)--(0.2047128,0.1506787)--(0.2060000,0.1510783)--(0.2080000,0.1532897)--(0.2100000,0.1574454)--(0.2120000,0.1635558)--(0.2140000,0.1716312)--(0.2160000,0.1816819)--(0.2180000,0.1937186)--(0.2200000,0.2077516)--(0.2220000,0.2237916)--(0.2240000,0.2418491)--(0.2260000,0.2619350)--(0.2280000,0.2840598)--(0.2300000,0.3082345)--(0.2320000,0.3344698)--(0.2340000,0.3627767)--(0.2360000,0.3931662)--(0.2380000,0.4256493)--(0.2400000,0.4602370)--(0.2420000,0.4969406)--(0.2440000,0.5357712)--(0.2460000,0.5767401)--(0.2480000,0.6198586)--(0.2500000,0.6651381)--(0.2520000,0.7125901)--(0.2540000,0.7622260)--(0.2560000,0.8140575)--(0.2580000,0.8680961)--(0.2600000,0.9243535)--(0.2620000,0.9828416)--(0.2640000,1.0435720)--(0.2660000,1.1065568)--(0.2680000,1.1718077)--(0.2700000,1.2393369)--(0.2712366,1.2822368)--(0.2720000,1.2657211)--(0.2740000,1.2236261)--(0.2760000,1.1832407)--(0.2780000,1.1445741)--(0.2800000,1.1076353)--(0.2820000,1.0724336)--(0.2840000,1.0389780)--(0.2860000,1.0072778)--(0.2880000,0.9773424)--(0.2900000,0.9491811)--(0.2920000,0.9228032)--(0.2940000,0.8982183)--(0.2960000,0.8754358)--(0.2980000,0.8544652)--(0.3000000,0.8353162)--(0.3020000,0.8179985)--(0.3040000,0.8025216)--(0.3060000,0.7888954)--(0.3080000,0.7771297)--(0.3100000,0.7672342)--(0.3120000,0.7592190)--(0.3140000,0.7530940)--(0.3160000,0.7488692)--(0.3180000,0.7465546)--(0.3200000,0.7461604)--(0.3220000,0.7476968)--(0.3240000,0.7511739)--(0.3260000,0.7566021)--(0.3280000,0.7639916)--(0.3300000,0.7733529)--(0.3320000,0.7846965)--(0.3340000,0.7980327)--(0.3360000,0.8133722)--(0.3380000,0.8307256)--(0.3400000,0.8501035)--(0.3420000,0.8715167)--(0.3440000,0.8949760)--(0.3460000,0.9204921)--(0.3480000,0.9480760)--(0.3500000,0.9777386)--(0.3520000,1.0094910)--(0.3540000,1.0433442)--(0.3560000,1.0793093)--(0.3580000,1.1173975)--(0.3600000,1.1576201)--(0.3620000,1.1999884)--(0.3640000,1.2445137)--(0.3660000,1.2912074)--(0.3680000,1.3400811)--(0.3700000,1.3911463)--(0.3720000,1.4444146)--(0.3740000,1.4998976)--(0.3760000,1.5576071)--(0.3780000,1.6175550)--(0.3800000,1.6797529)--(0.3820000,1.7442129)--(0.3840000,1.8109470)--(0.3859335,1.8776345)--(0.3860000,1.8761854)--(0.3880000,1.8334968)--(0.3900000,1.7925147)--(0.3920000,1.7532482)--(0.3940000,1.7157064)--(0.3960000,1.6798984)--(0.3980000,1.6458334)--(0.4000000,1.6135205)--(0.4020000,1.5829692)--(0.4040000,1.5541887)--(0.4060000,1.5271884)--(0.4080000,1.5019777)--(0.4100000,1.4785661)--(0.4120000,1.4569631)--(0.4140000,1.4371784)--(0.4160000,1.4192215)--(0.4180000,1.4031021)--(0.4200000,1.3888300)--(0.4220000,1.3764149)--(0.4240000,1.3658668)--(0.4260000,1.3571953)--(0.4280000,1.3504106)--(0.4300000,1.3455226)--(0.4320000,1.3425413)--(0.4340000,1.3414769)--(0.4360000,1.3423394)--(0.4380000,1.3451392)--(0.4400000,1.3498864)--(0.4420000,1.3565914)--(0.4440000,1.3652645)--(0.4460000,1.3759162)--(0.4480000,1.3885570)--(0.4500000,1.4031973)--(0.4520000,1.4198478)--(0.4540000,1.4385192)--(0.4560000,1.4592220)--(0.4580000,1.4819672)--(0.4600000,1.5067654)--(0.4620000,1.5336276)--(0.4640000,1.5625648)--(0.4660000,1.5935878)--(0.4680000,1.6267077)--(0.4700000,1.6619358)--(0.4720000,1.6992830)--(0.4740000,1.7387606)--(0.4760000,1.7803800)--(0.4780000,1.8241525)--(0.4800000,1.8700894)--(0.4820000,1.9182023)--(0.4840000,1.9685026)--(0.4860000,2.0210019)--(0.4880000,2.0757120)--(0.4900000,2.1326444)--(0.4920000,2.1918111)--(0.4940000,2.2532237)--(0.4960000,2.3168942)--(0.4980000,2.3828346)--(0.5000000,2.4510568)--(0.5006303,2.4730322)--(0.5006303,2.4730322)--(0.5020000,2.4399984)--(0.5040000,2.3931755)--(0.5060000,2.3480373)--(0.5080000,2.3045926)--(0.5100000,2.2628504)--(0.5120000,2.2228198)--(0.5140000,2.1845098)--(0.5160000,2.1479296)--(0.5180000,2.1130882)--(0.5200000,2.0799949)--(0.5202441,2.0760767)--(0.5220000,2.0228899)--(0.5240000,1.9638239)--(0.5260000,1.9063778)--(0.5280000,1.8505600)--(0.5300000,1.7963793)--(0.5320000,1.7438442)--(0.5340000,1.6929635)--(0.5360000,1.6437459)--(0.5380000,1.5962003)--(0.5400000,1.5503355)--(0.5420000,1.5061605)--(0.5440000,1.4636840)--(0.5460000,1.4229153)--(0.5480000,1.3838632)--(0.5500000,1.3465370)--(0.5520000,1.3109457)--(0.5540000,1.2770985)--(0.5560000,1.2450046)--(0.5580000,1.2146735)--(0.5600000,1.1861143)--(0.5620000,1.1593364)--(0.5640000,1.1343494)--(0.5660000,1.1111627)--(0.5680000,1.0897858)--(0.5700000,1.0702283)--(0.5720000,1.0524999)--(0.5740000,1.0366102)--(0.5760000,1.0225689)--(0.5780000,1.0103860)--(0.5800000,1.0000711)--(0.5820000,0.9916343)--(0.5840000,0.9850853)--(0.5860000,0.9804344)--(0.5880000,0.9776914)--(0.5900000,0.9768666)--(0.5920000,0.9779700)--(0.5940000,0.9810118)--(0.5960000,0.9860025)--(0.5980000,0.9929522)--(0.6000000,1.0018713)--(0.6020000,1.0127703)--(0.6040000,1.0256596)--(0.6060000,1.0405499)--(0.6080000,1.0574517)--(0.6081563,1.0588572)--(0.6100000,1.0316479)--(0.6120000,1.0038394)--(0.6140000,0.9778164)--(0.6160000,0.9535881)--(0.6180000,0.9311641)--(0.6200000,0.9105540)--(0.6220000,0.8917674)--(0.6240000,0.8748139)--(0.6260000,0.8597033)--(0.6280000,0.8464452)--(0.6300000,0.8350496)--(0.6320000,0.8255262)--(0.6340000,0.8178850)--(0.6352786,0.8139910)--(0.6360000,0.8023218)--(0.6380000,0.7711696)--(0.6400000,0.7417850)--(0.6420000,0.7141774)--(0.6440000,0.6883563)--(0.6460000,0.6643310)--(0.6480000,0.6421111)--(0.6500000,0.6217061)--(0.6520000,0.6031257)--(0.6540000,0.5863796)--(0.6560000,0.5714773)--(0.6580000,0.5584288)--(0.6600000,0.5472438)--(0.6620000,0.5379322)--(0.6640000,0.5305039)--(0.6660000,0.5249689)--(0.6680000,0.5213372)--(0.6700000,0.5196189)--(0.6720000,0.5198241)--(0.6740000,0.5219631)--(0.6760000,0.5260460)--(0.6780000,0.5320831)--(0.6800000,0.5400849)--(0.6820000,0.5500617)--(0.6840000,0.5620240)--(0.6860000,0.5759822)--(0.6880000,0.5919471)--(0.6900000,0.6099291)--(0.6920000,0.6299390)--(0.6940000,0.6519874)--(0.6960000,0.6760853)--(0.6980000,0.7022435)--(0.7000000,0.7304729)--(0.7020000,0.7607844)--(0.7040000,0.7931890)--(0.7060000,0.8276980)--(0.7080000,0.8643223)--(0.7100000,0.9030732)--(0.7120000,0.9439621)--(0.7138882,0.9845379)--(0.7140000,0.9821042)--(0.7160000,0.9394541)--(0.7180000,0.8985108)--(0.7200000,0.8592832)--(0.7220000,0.8217805)--(0.7240000,0.7860118)--(0.7260000,0.7519863)--(0.7280000,0.7197132)--(0.7300000,0.6892019)--(0.7320000,0.6604615)--(0.7340000,0.6335016)--(0.7360000,0.6083315)--(0.7380000,0.5849607)--(0.7400000,0.5633988)--(0.7420000,0.5436553)--(0.7440000,0.5257399)--(0.7460000,0.5096622)--(0.7480000,0.4954320)--(0.7500000,0.4830591)--(0.7520000,0.4725532)--(0.7540000,0.4639244)--(0.7560000,0.4571824)--(0.7580000,0.4523374)--(0.7600000,0.4493994)--(0.7620000,0.4483785)--(0.7640000,0.4492847)--(0.7660000,0.4521284)--(0.7680000,0.4569198)--(0.7700000,0.4636692)--(0.7720000,0.4723870)--(0.7740000,0.4830836)--(0.7760000,0.4957695)--(0.7780000,0.5104552)--(0.7800000,0.5271513)--(0.7820000,0.5458685)--(0.7840000,0.5666175)--(0.7860000,0.5894089)--(0.7880000,0.6142537)--(0.7900000,0.6411628)--(0.7920000,0.6701470)--(0.7940000,0.7012173)--(0.7960000,0.7343848)--(0.7980000,0.7696607)--(0.8000000,0.8070560)--(0.8020000,0.8465820)--(0.8040000,0.8882499)--(0.8060000,0.9320712)--(0.8080000,0.9780573)--(0.8100000,1.0262195)--(0.8120000,1.0765694)--(0.8140000,1.1291187)--(0.8160000,1.1838789)--(0.8180000,1.2408617)--(0.8200000,1.3000790)--(0.8220000,1.3615426)--(0.8240000,1.4252644)--(0.8260000,1.4912562)--(0.8280000,1.5595303)--(0.8285851,1.5799356)--(0.8300000,1.5495185)--(0.8320000,1.5079795)--(0.8340000,1.4681531)--(0.8360000,1.4300484)--(0.8380000,1.3936745)--(0.8400000,1.3590406)--(0.8420000,1.3261559)--(0.8440000,1.2950297)--(0.8460000,1.2656712)--(0.8480000,1.2380899)--(0.8500000,1.2122951)--(0.8520000,1.1882964)--(0.8540000,1.1661031)--(0.8560000,1.1457250)--(0.8580000,1.1271715)--(0.8600000,1.1104524)--(0.8620000,1.0955774)--(0.8640000,1.0825563)--(0.8660000,1.0713988)--(0.8680000,1.0621148)--(0.8700000,1.0547143)--(0.8720000,1.0492073)--(0.8740000,1.0456037)--(0.8760000,1.0439137)--(0.8780000,1.0441473)--(0.8800000,1.0463148)--(0.8820000,1.0504264)--(0.8840000,1.0564925)--(0.8860000,1.0645232)--(0.8880000,1.0745292)--(0.8900000,1.0865208)--(0.8920000,1.1005085)--(0.8940000,1.1165030)--(0.8960000,1.1345148)--(0.8980000,1.1545546)--(0.9000000,1.1766332)--(0.9020000,1.2007614)--(0.9040000,1.2269499)--(0.9060000,1.2552099)--(0.9080000,1.2855521)--(0.9100000,1.3179877)--(0.9120000,1.3525277)--(0.9140000,1.3891833)--(0.9160000,1.4279656)--(0.9180000,1.4688860)--(0.9200000,1.5119558)--(0.9220000,1.5571863)--(0.9240000,1.6045890)--(0.9260000,1.6541753)--(0.9280000,1.7059570)--(0.9300000,1.7599455)--(0.9320000,1.8161527)--(0.9340000,1.8745901)--(0.9360000,1.9352697)--(0.9380000,1.9982033)--(0.9400000,2.0634029)--(0.9420000,2.1308804)--(0.9432819,2.1753333)--(0.9440000,2.1597898)--(0.9460000,2.1176562)--(0.9480000,2.0772320)--(0.9500000,2.0385264)--(0.9520000,2.0015485)--(0.9540000,1.9663073)--(0.9560000,1.9328121)--(0.9580000,1.9010721)--(0.9600000,1.8710967)--(0.9620000,1.8428951)--(0.9640000,1.8164768)--(0.9660000,1.7918512)--(0.9680000,1.7690278)--(0.9700000,1.7480161)--(0.9720000,1.7288258)--(0.9740000,1.7114665)--(0.9760000,1.6959479)--(0.9780000,1.6822797)--(0.9800000,1.6704718)--(0.9820000,1.6605339)--(0.9840000,1.6524761)--(0.9860000,1.6463082)--(0.9880000,1.6420403)--(0.9900000,1.6396824)--(0.9920000,1.6392446)--(0.9940000,1.6407372)--(0.9960000,1.6441703)--(0.9980000,1.6495542)--(1.0000000,1.6568992);
\fill[clay] (0.2047128,0.1506787) circle (1.8pt);
\fill[clay] (0.0579787,2.7707311) circle (1.8pt);
\end{tikzpicture}\par\smallskip
\caption{One period of the two unrestricted profiles. Horizontal coordinates are $z/\Gamma$ and $y/\Gamma$, respectively. Dots mark the global extremes. The minimum of $P$ occurs at a corner. The minimum of $Q$ occurs inside a smooth arc. The curves use Theorem~\ref{th:profiles} and Theorem~\ref{th:trough13}.}\label{fig:profiles13}\end{figure}

\topic{Reading the phase.}
Multiplying a large horizon by $1/\sigma=80-16\sqrt{17}\simeq14.03$
increases $g$ by $\Gamma+o(1)$. The centered ratio thus returns
asymptotically to the same height. The horizon itself has no fixed
additive period. The twelve lines used below give eleven arcs because
the first and last pieces are parts of the same arc across the seam.

\topic{Proof structure.}
Sections~\ref{sec:blocks} and~\ref{sec:order} prove Theorem~\ref{th:main}.
The sharper proof starts again from just
\begin{equation}\label{eq:main}
 \kappa t_0/R\le A_3(R)\le C t_0
\end{equation}
for fixed positive constants and all large $R$.
The lower bound follows from one repeated block and the upper bound
from Appendix~\ref{sec:invariant}. In particular the signed comparison
in Appendix~\ref{sec:shadow} is an independent route to the order
estimate. Sections~\ref{sec:family}--\ref{sec:cut} identify the sharp
excess, and Sections~\ref{sec:price}--\ref{sec:ext} convert it to a ratio
and evaluate its extrema. The finite inequalities in the appendices
enter the proof. The plots illustrate the resulting formulas.

\topic{How much accuracy is lost by using a constant?}
The extreme values in Section~\ref{sec:ext} imply that the centered
ratio has subsequences tending to approximately $2.42681$ and $2.45825$.
Even the best fixed correction, their midpoint, leaves a limiting
worst absolute error of about $0.01572$. Indeed, the larger distance
to two endpoints is at least half their separation, and the midpoint
attains that bound on the entire interval. This statement concerns
the limiting profile. It gives no finite horizon at which the
asymptotic error is already smaller than the oscillation.

\section{A three-date cycle}\label{sec:blocks}

Along the dominant eigendirection a turn multiplies shared mass by
$\sigma$. Over many turns the observed ratio gains $\Gamma$ per turn
asymptotically. The location of an extra date
matters. Deep inside the cycle, its effect is seen through a
projection. Immediately before reading the result, the same date
acts by its full matrix. Both operations occur in the optimum.

\subsection{Three dates and their projection}

We use the cycle and collection rows of Candler
\cite[Sections 5 and 7.4]{two}. Name the states A, B and C.
A seed reads B everywhere and pays $(1,0,0)$. Subtract the two
inherited B values, one in each recursion. Both constants pass
unchanged through every later update. Until collection, C stays
at C at zero loss. Let $(x,y;u',v')$ denote the shared and split
columns on A and B, initially $(1,0;1,0)$.

In each menu in Table~\ref{tab:menus}, the first row pays zero.
The rest of each row's probability goes to C. The second row
moves a quarter unit there, at a loss that makes the two shared
values equal. The first row maximizes split continuation. Every
listed row puts at least half its mass on C. Losses are computed in
recursion order, so the menus can be fixed before evaluation.

\begin{table}[ht]
\centering
\caption{One output, with probabilities listed in A, B order.}
\label{tab:menus}
\smallskip
\begin{tabular}{@{}ccccc@{}}\toprule
Menu & First row & Second row & Loss & Shared and split output\\\midrule
$H$ & $(1/2,0)$ & $(1/4,0)$ & $x/4$ & $(x/2,u'/2+x/4)$\\
$M$ & $(1/4,1/4)$ & $(0,1/4)$ & $x/4$ & $((x+y)/4,(x+u'+v')/4)$\\
$l$ & $(0,1/4)$ & $(0,0)$ & $y/4$ & $(y/4,(y+v')/4)$\\\bottomrule
\end{tabular}
\end{table}

Write $H_0=(H,M)$ and $L_0=(M,l)$ for the two-output updates.
They preserve $x\ge y\ge0$ and $u'\ge v'\ge0$ and do not
increase $x$. A turn applies $H_0,L_0,L_0$ in that order.
In matrix notation on pairs of columns $D=(X,W)$ it is
\begin{equation}\label{eq:cycle}
 \mathcal C D=(MX,MW+NX),\qquad
 M=\frac1{64}\begin{pmatrix}4&2\\1&1\end{pmatrix},\quad
 N=\frac1{64}\begin{pmatrix}9&2\\3&2\end{pmatrix}.
\end{equation}
Here $M$ in a matrix expression denotes the whole shared turn.

\topic{One turn by hand.}
Apply the two matrices to the seed. With C included as the last
coordinate, the successive values are
\[
\begin{array}{lccc}
 \text{update}& J & S & S(\mathrm B)/J(\mathrm B)\\ \hline
 H_0 &(2,1,0)/4 &(3,2,0)/4&2\\
 L_0 &(3,1,0)/16 &(7,3,0)/16&3\\
 L_0 &(4,1,0)/64 &(13,4,0)/64&4 .
\end{array}
\]
The final ratio at B is four. The shared cost there is only $1/64$.
A second seed that reads B copies these two values as constants into
the next block. Repeating the block 64 times meets the unit floor at
a horizon of 256. This is a feasible construction, with no claim of
optimality at that horizon.

\subsection{The cost and the gain of a turn}
The two eigenvalues of $M$ separate what survives many turns from what
decays. The split column also receives $NX$ on every turn. Those
contributions add at the dominant eigenvalue, which is the source
of the linear term in $h$ below.

Put $w=\sqrt{17}$, $\nu=(5-w)/128$, $\rho=\nu/\sigma$ and
\[
 P_0=(M-\nu I)/(\sigma-\nu),\quad Q_0=I-P_0,\quad
 C_0=(P_0NQ_0+Q_0NP_0)/(\sigma-\nu).
\]
For any $h\ge1$, writing $(X_h,W_h)=\mathcal C^hD$, we have
\begin{equation}\label{eq:offset}
 \sigma^{-h}(X_h,W_h-h\Gamma X_h)
 =\mathcal P D+O(h\rho^h\|D\|),\qquad
 \mathcal P D=(P_0X,P_0W+C_0X).
\end{equation}
Indeed $P_0,Q_0$ are complementary projections, $M=\sigma P_0+\nu Q_0$
and $P_0NP_0=\sigma\Gamma P_0$. In the split bonus
$\sum_{i=0}^{h-1}M^{h-1-i}NM^i$, the two mixed terms each
have coefficient $(\sigma^h-\nu^h)/(\sigma-\nu)$ and the
$Q_0NQ_0$ term has coefficient $h\nu^{h-1}$.

Write $P_0=v u^\top$ with $v=(1,(w-3)/4)^\top$, $u^\top v=1$.
Set $e=(v,C_0v)$, $f=(0,v)$ and $E_H=H_0e$.
Since $C_0=P_0 C_0+C_0P_0$,
\[
 \mathcal P D=pe+\pi f,\quad
 p=u^\top X,\qquad \pi=u^\top W+u^\top C_0X .
\]
Write $l=\pi/p$ when $p>0$. The shear
$(X,W)\mapsto(X,W+\tau X)$ commutes with $H_0,L_0$
and with $\mathcal P$.

\subsection{Repeating a block}
Let $(j_k,s_k)$ be the observation at B after a seed and $k$ turns.
The block has length $n_k=1+3k$. The entry $(P_0)_{21}=1/\sqrt{17}$
in \eqref{eq:offset} gives
\begin{equation}\label{eq:bare}
 j_k\sim \sigma^k/\sqrt{17},\qquad s_k/j_k=k\Gamma+O(1).
\end{equation}
Take $k=\lceil(R+C)/\Gamma\rceil$ with $C$ fixed large enough that the ratio
is at least $R+1$. Then $\sigma^k\asymp t_0$, so the positive excess
per date is at least $j_k/n_k\gg t_0/R$. This proves the first bound
in \eqref{eq:main}.

For a prescribed horizon choose
$k=\lfloor(\ln T-\ln\ln T)/\ell\rfloor-d$ with $d$ a fixed positive
integer. Eventually $n_k\le4\ln T/\ell$ and
$j_k\ge \e^{d\ell}\ln T/(2\sqrt{17}\,T)$. The $\lfloor T/n_k\rfloor$
complete copies therefore supply shared cost at least
$\ell\e^{d\ell}/(16\sqrt{17})$. Choose $d$ so that this is at least one.
A common zero-loss row reading B fills any unused dates. Both costs add
over the copies, so their ratio is still $k\Gamma+O(1)=g(T)+O(1)$.
This proves the lower estimate for $D_3$ in Theorem~\ref{th:main}.

\section{Why a logarithm is lost}\label{sec:order}
Consider the best excess seen so far, including the option of taking zero,
\[
 \Omega_n=\max\bigl(\{0\}\cup\{S_j(i)-RJ_j(i):0\le j\le n,\ i\in E\}\bigr).
\]
A one-date estimate on this record can be sharp at a particular
date and still be a poor estimate after summing over time.
The next statement bounds the entire increase before another
$\lfloor R\rfloor$ dates have elapsed.

\begin{proposition}[Uniform record bound]\label{prop:window}
There is a constant $C$ independent of the model, $R$ and the starting
date $n$ such that
\begin{equation}\label{eq:C}
 0\le\Omega_{n+h}-\Omega_n\le Ct_0
       \qquad(0\le h\le\lfloor R\rfloor).
\end{equation}
\end{proposition}

Here is the reason for the length of the window. On each date
remove the extra shared cost above the continuation value, keeping
the rows that the original trajectory chose. After $r$ dates the split
cost removed is at most $r$ times the shared cost removed. For $r\le R$
this can only increase the excess in the comparison. The surviving
shared values contract in span by at least a factor of two per date.

Contraction alone would still give the wrong scale. When the span is
large, Appendix~\ref{sec:invariant} shows that the state carrying the
largest centered shared cost has too negative an excess to set a record.
Only the second input can contribute positively to a new record. Appendix~\ref{sec:shadow} bounds its
total contribution by a geometric sum. Once the span reaches order
$t_0$, contraction finishes the proof. This argument allows a different
minimum at every date.

\subsection{Proof of Theorem~\ref{th:main}}

Put $h=\lfloor R\rfloor$ and write $T=mh+u$ with $0\le u<h$.
The initial $u$ dates contribute no increase to the record because the signed comparison
from zero stays zero. Applying Proposition~\ref{prop:window}
successively to the $m$ remaining windows yields
\begin{equation}\label{eq:AU}
 A_3(R)\le Ct_0/h=O(\e^{-R/c}/R).
\end{equation}
For $J=J_T(i)\ge1$,
\[
 S_T(i)/J\le R+(T/J)A_3(R)\le R+T A_3(R).
\]
Take $R=g(T)$ for sufficiently large $T$. Since
$T\e^{-g(T)/c}=\ln T$ and $g(T)/\ln T\to c$, the last term is
bounded. Thus $D_3(T)\le g(T)+O(1)$.

Together with \eqref{eq:bare} and the repetitions above this
proves both estimates. \done

\section{Schedules that attain the periodic profile}\label{sec:family}
The basic cycle fixes the growth rate. Its ends affect the answer
at order one. At the beginning, a short preparation changes the
coefficient of $\sigma^k$. At the end, a sequence of collection
dates converts the remaining two coordinates to one observation.
Between them we can insert a few individual dates. We first compute
which lines these operations supply. The harder converse will allow
arbitrary schedules on both sides of a repeated block.

\subsection{The two ends}

For preparation use $H_0$ with the second loss in $H$ changed
to one. Its shared choice wins since $x\le4/3$ inductively.
The update
\begin{equation}\label{eq:prepare}
 (x,y;u',v')\mapsto
 (1+x/4,(x+y)/4;\,1+u'/2,(x+u'+v')/4)
\end{equation}
preserves both orders. Its linear part is triangular with a
simple eigenvalue $1/2$ and three eigenvalues $1/4$. After $n$
dates the distance to its fixed point
$D_0=(4/3,4/9;2,10/9)$ is $O(2^{-n})$. Apply two more
$L_0$ dates. The limiting input to the turns is
$D_*=L_0^2D_0=(5/36,1/36;35/72,1/8)$.
All subsequent losses in Table~\ref{tab:menus} are at most $1/3$.

For collection allow state C to move. On the full columns of state values,
now denoted $(x,y,z)$ and $(u',v',w')$, set
\begin{align}
 (x,y,z)&\mapsto ((x+y)/2,(x+3y)/4,(y+z)/2),\nonumber\\
 (u',v',w')&\mapsto ((u'+v')/2,(u'+3v')/4,(v'+w')/2)
                      +(x-z)(1,1,0)/4 .\label{eq:harvest}
\end{align}
Use the displayed shared rows at zero loss and in A and B also
move $1/4$ from A to C for loss $(x-z)/4$. Every row has at
least half its mass on B. The two orders persist by subtraction,
so the bonus is admissible and the displayed split continuations
are maximal. Initially $z=w'=0$. The quantities $x-y$ and $x-z$
shrink by factors $1/4$ and $1/2$, while $x+2y$ is invariant.
Summing the bonuses gives the B readout after $n$ dates
\begin{equation}\label{eq:read}
 G_n(X,W)=\big(L_nX,L_nW+(1-2^{-n})x/2\big),\qquad
 L_n X=\frac{x+2y-4^{-n}(x-y)}3 .
\end{equation}
The same linear expression applies after centering the split
column by a multiple of the shared column. In particular $G_n$
commutes with the corresponding shear of the output pair.

Write $G_\infty=\lim_n G_n$, $\mathcal P D_*=p_*(e+l_*f)$
and $G_\infty e=(q_*,q_*r_*)$. Since $G_\infty f=(0,q_*)$,
multiplication gives
\begin{equation}\label{eq:factors}
\begin{aligned}
 p_*&=5/72+19w/1224,& l_*&=(979+3w)/272,\\
 q_*&=(w-1)/6,& r_*&=(163+35w)/272,\\
 a&=p_*q_*=7/216+11w/1224,& b&=l_*+r_*=(571+19w)/136 .
\end{aligned}
\end{equation}

\subsection{Two ways to change the phase}\label{sec:mixed}

Direct substitution gives
\[
 \mathcal P L_0 e=\alpha(e+\Delta f),\qquad
 \mathcal P L_0 f=\alpha f,\qquad
 \alpha=\frac{17+w}{68},\quad \Delta=\frac{275-3w}{272}.
\]
Thus an $L_0$ date between two long runs multiplies the leading
mass by $\alpha$ and shifts the ratio by $\Delta$. A terminal
word $U$ acts without the second projection. Letters $H,L$ in
a word mean $H_0,L_0$ in chronological order. In particular
$HLL$ represents $\mathcal C$.

Associate a line $m(t+d)$ to each of the following choices.
\begin{itemize}
\item For an integer $j\ge0$ insert $j$ separated $L_0$ dates.
Use $(m,d)=(\alpha^j,j\Delta)$.
\item For a word $U$ append it just before collection. Writing
$(Q,T')=G_\infty Ue$, use $(m,d)=(Q/q_*,T'/Q-r_*)$.
\item For either choice a fixed integer offset $h$ in the number
of turns changes the pair to $(\sigma^h m,d+h\Gamma)$.
\end{itemize}

The entries of Table~\ref{tab:lines13}, in order, define
$(m_i,d_i)$, $1\le i\le12$. Let $t_0'=0$, $t_{12}'=\Gamma$, and
\[
 t_i'=\frac{m_i d_i-m_{i+1}d_{i+1}}{m_{i+1}-m_i}
 \quad(1\le i\le11).
\]
Define $F(t)=\max_i m_i(t+d_i)$ on $[0,\Gamma]$ and extend to the
line by $F(t+\Gamma)=F(t)/\sigma$. In this section $F$ is a scalar
function. We write $G$ for a terminal readout when a map is needed.

\begin{table}[ht]
\centering
\caption{Active lines in order of increasing reversed phase.
The last three numerical columns are rounded for orientation.
The first two columns specify the exact coefficients.}\label{tab:lines13}
\smallskip
\begin{tabular}{@{}crrrr@{}}
\toprule
Insertions or word & $h$ & $m_i$ & $d_i$ & $t_{i-1}'$\\
\midrule
1&0&0.310634& 0.965554&0.000000\\
3&$-1$&0.420546&0.707296&0.022592\\
5&$-2$&0.569349&0.449038&0.280850\\
7&$-3$&0.770804&0.190780&0.539108\\
0&0&1.000000&0.000000&0.641606\\
2&$-1$&1.353833&$-0.258258$&0.988146\\
4&$-2$&1.832863&$-0.516516$&1.246404\\
6&$-3$&2.481390&$-0.774774$&1.504662\\
$HLHLL$&$-2$&3.053975&$-0.948926$&1.703641\\
$HL$&$-1$&3.280776&$-1.005369$&1.765388\\
$L$&$-1$&4.138261&$-1.185634$&1.875338\\
1&$-1$&4.358290&$-1.223812$&1.941859\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[Attainable lines]\label{lem:attain}
For each entry $i$ and all sufficiently large integers $k$,
a schedule of length $n_i$ read at B gives shared and split
costs $(j_i,s_i)$ with
\begin{equation}\label{eq:attain}
 \begin{aligned}
 n_i&=3k+O(\ln k),\qquad \sigma^{-k}j_i=a m_i+O(k^{-2}),\\
 \sigma^{-k}(s_i-k\Gamma j_i)&=a m_i(b+d_i)+O(k^{-2}).
 \end{aligned}
\end{equation}
Any finite concatenation adds both costs exactly.
\end{lemma}
\proof Take $n=\lceil4\ln k/\ln2\rceil$ preparation and $n$
collection dates. After preparation apply the two fixed $L_0$
dates and then $k+h$ turns, with the changes prescribed above.
For $j$ insertions use $j+1$ runs, the first $j$ each of $n$
turns and the last containing the remaining turns. Every run has
at least $n$ turns eventually. For a terminal word use a single
run followed by that word.

Scale each run of length $r$ in turns by $\sigma^{-r}$ and
subtract $r\Gamma$ times its shared column from its split column.
The shears commute through the intervening linear maps and the
readout, so these normalizations accumulate exactly. By
\eqref{eq:offset} each normalized run differs from $\mathcal P$
in operator norm by $O(k^{-3})$ since $\rho<1/2$ and $r\ge n$.
The preparation and collection errors are $O(k^{-4})$. There are
only a bounded number of factors, all uniformly bounded. Replacing
them by their limits therefore costs $O(k^{-3})$ in the normalized
pair. Before collection, $j$ insertions thus give the limiting
pair $p_*\alpha^j(e+(l_*+j\Delta)f)$. A terminal word instead
gives $p_* U(e+l_*f)$, where $G_\infty Uf=(0,Q)$ by the shear
identity. Apply $G_\infty$ and restore the offset by multiplying
the mass by $\sigma^h$ and adding $h\Gamma$ to the ratio.
This gives \eqref{eq:attain}. Each new seed
reads precisely the previous B, so the constants subtracted at
the start give the claimed addition. Zero-loss dates reading B
supply arbitrary padding. \done

For $k=\lceil(R-b)/\Gamma\rceil$ put $t=k\Gamma+b-R$.
Then $0\le t<\Gamma$, $R/n_i=\lambda^{-1}+O(\ln R/R)$ and
$\e^{R/c}\sigma^k=\e^{(b-t)/c}$. Taking the best entry gives
\begin{equation}\label{eq:attainlower}
 \EE(R)\ge (a/\lambda)\e^{(b-t)/c}F(t)-O(\ln R/R).
\end{equation}
As $F(t)\ge\alpha(t+\Delta)\ge\alpha\Delta>0$ on this interval,
this proves the lower bound in \eqref{eq:main} independently of the
upper estimate.

\section{Closure under composition}\label{sec:env}
Each modification multiplies the shared cost by $m$ and shifts the
ratio by $d$. If two modifications can be evaluated independently,
their multipliers multiply and their shifts add. To use the same envelope
at both ends of a schedule we must therefore control all such pairs,
including changes by an integer number of complete turns.

\topic{Closing the lines under composition.}
Exact field comparisons give strictly increasing $m_i$ and $t_i'$,
and $\sigma F(\Gamma)=F(0)$. Hence each line is active on its
indicated interval and the first and last are translates. We need
\begin{equation}\label{eq:comp13}
 m_i m_j\sigma^h(t+d_i+d_j+h\Gamma)\le F(t)
 \qquad(0\le t\le\Gamma,\ h\in\mathrm Z).
\end{equation}
For $h=-3$ the argument at $t=\Gamma$ is nonpositive for every
pair. At $h=3$ the argument at zero is at least
$\sigma\Gamma/(1-\sigma)$, so further increments cannot improve
the line. For $-2\le h\le3$ check the thirteen nodes. The
$78\cdot6\cdot13=6084$ comparisons in \texttt{v1.3/center/verify.py}
hold in $\mathrm Q(\sqrt{17})$. Affinity gives the result between
nodes. Taking the identity line as one factor shows that $F$ on
the whole line is the supremum of all the lines and their integer
translates. In particular
\[
 m_i F(t+d_i)\le F(t),\qquad \alpha F(t+\Delta)\le F(t).
\]

\topic{What a uniform loss buys.}
Write $t=b-z$ and consider the candidate alone. Put
\[
 C(t)=\lambda^{-1}a\exp((b-t)/c)F(t),\quad
 B=C(t_3'),\qquad M_0=\lambda^{-1}ca\exp(b/c-1).
\]
On piece $i$ let $u=(t+d_i)/c$. Then
\[
 C(t)/M_0=m_i\exp(d_i/c)\,u\exp(1-u).
\]
Its derivative in $t$ has the sign of $1-u$. In particular there is
no interior minimum. Exact interval comparisons give
$d_i+c\ln m_i<0$ except for the identity line and
$t_4'<c<t_5'$. Thus $C$ attains $M_0$ only at $t=c$ modulo $\Gamma$.
The thirteen endpoint values give $B$ as the unique minimum modulo
the period. Outward logarithm bounds give
\begin{equation}\label{eq:discount13}
 c\ln(M_0/B)<0.031441 .
\end{equation}
All these comparisons in \texttt{v1.3/center/extrema.py} concern only
the specified lines and precede the upper bound on $P$. They give,
on writing $U_c(w)=c\exp(w/c-1)$,
\begin{equation}\label{eq:sandwich}
 (B/M_0)U_c(w)\le F(w)\le U_c(w)\qquad(w\in\mathrm R).
\end{equation}
Indeed the lower estimate is the minimum comparison for $C$.
For the upper estimate use $v\le U_c(v)$, the tangent inequality
at $v=c$. Since $m_i\exp(d_i/c)\le1$,
\[
 m_i(w+d_i)\le m_i U_c(w+d_i)
              =m_i\exp(d_i/c)U_c(w)\le U_c(w).
\]
Both bounds extend to the entire line because a translation by
$\Gamma$ multiplies each function by $1/\sigma$.

Suppose $H(L)\le A F(D-L)$ for every price $L$, where $A>0$ and
$D$ is real. A mass multiplier $m>0$ and a ratio increment $d$
change the reading to $mH(L-d)$. If $d+c\ln m\le-0.031441$,
then \eqref{eq:discount13} gives $m\exp(d/c)\le B/M_0$.
Using both sides of \eqref{eq:sandwich} yields
\begin{equation}\label{eq:samecap}
 mH(L-d)\le A m U_c(D-L+d)\le A(B/M_0)U_c(D-L)\le A F(D-L).
\end{equation}
Thus a sufficiently large loss in height permits an arbitrary
change in phase while preserving the same bound.
\section{An upper bound uniform in both ends}\label{sec:cut}

The obstruction to an upper bound is a schedule with no obvious
division into preparation, repetitions and collection. We need to
find this division in just one schedule close enough to the supremum.
The late location of the repetitions matters. It leaves too few dates
for a fresh unit loss to reach the observed state at the exponentially
small cost required here.

We let both ends vary arbitrarily. By Theorem~\ref{th:phase8}
of Appendix~\ref{sec:eight} there is a repaired word of quarter-grid
rows whose observed pair satisfies
\[
 T=\lambda R+O(\ln R),\quad j=O(Rt_0),\quad
 (s-Rj)/T\ge (1-O(\ln R/R))A_3(R).
\]
Each update is a unit $(1+qJ,1+pS)$ or a tie
$(pJ,pS+(p-q)J)$ with $pJ\ge qJ$. After relabeling states between
dates there are $h\ge a_0 R/(\ln R)^2$ aligned turns on a zero
reference for a fixed $a_0>0$, followed by at most
$\lfloor R/(2c\ln4)\rfloor$ dates.

Write $\mathcal D$ for the finite preparations of
Appendix~\ref{sec:support}, starting at zero with a pure zero
reference. A formal terminal readout selects a final state after
a finite sequence of tie maps with bonuses of either sign.
Both classes use quarter-grid rows satisfying \eqref{eq:caps}.

\topic{What the cut retains.}
Consider the observation from right to left. The final reading uses
the output of $h$ full turns. Those turns receive two columns from
the preparation. After discarding an error we will bound, only two
numbers from each end matter.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}\toprule
Part & Information retained & Role in the bound\\ \midrule
Preparation & $p,\pi$ & Dominant mass and split offset\\
Repeated turns & $\sigma^h,h\Gamma$ & Decay of mass and growth of ratio\\
Terminal sequence & $q,s_e$ & Mass and split value read from $e$\\
\bottomrule\end{tabular}
\end{center}
The preparation and terminal sequence need not be fixed as $R$ grows.
The relative estimate below is what permits both to vary.

The aim of the next estimate is relative accuracy. An absolute
error that is small compared with the input can still overwhelm the
tiny final observation. We keep the shared and split residuals together
until the terminal observation has been taken.

\subsection{A two-sided spectral estimate}
Take $N=\lfloor R/\Gamma\rfloor$, $z=R-N\Gamma$. The selected
run lies between a finite preparation $(X,W)\in\mathcal D$ and
a formal terminal readout $G$. In the notation of
Section~\ref{sec:blocks} write
\[
 \mathcal P(X,W)=pe+\pi f,\qquad Ge=(q,s_e),\qquad Gf=(0,q).
\]
Uniformly over the selected words,
\[
 \left|s-Rj-\sigma^h\{p s_e+\pi q+(h\Gamma-R)pq\}\right|
 \le C R^2\e^{-R/c}\rho^h,\qquad \rho=\nu/\sigma<1 .
\]
\proof\textit{The preparation.}\enspace
The minimizing pair on the block is zero. Since the shared minimum
is nondecreasing, it was zero at all earlier dates. Also
$0\le S_i\le T J_i$ on the original affine word. Thus every zero
shared column has zero split value. Collapse these columns to one
reference. The minimizing row is supported on them, so every other
row places at most half its mass elsewhere. Merging columns contracts
variation and preserves the quarter grid. A pure output at the
reference and copies of this output in any vacant slots give the
required finite preparation in $\mathcal D$.

\topic{Which suffix rows matter?}
For some fixed $C_j>0$ the original observation satisfies
$j\le C_j R\e^{-R/c}$ by the proof of Theorem~\ref{th:phase8}. Hence
\[
 4^n j\le C_j R\exp(-R/(2c))<1
\]
for all large $R$. At the $k$th date after the block, call a
coordinate visible if $4^kJ_i<1$. At $k\ge1$ a visible output
cannot be a unit. Denote its two rows by $P,Q$, with $P$ the
continuation row. Its shared value is $J'=PJ$, and the original
nonnegative tie implies $QJ\le J'$. Every positive entry in
\emph{either} row is at least $1/4$. Thus each predecessor used by
either row has shared value at most $4J'$ and is visible at $k-1$.
This also traces a dependence entering only through the split bonus.

At the exit of the block take the original board. Apply the
formal tie rule throughout the suffix, retaining both rows at
each output. Inductively at every $k$ the two trajectories agree
on the visible set because every required predecessor was visible
at $k-1$. In particular they agree at the observation, which is
visible by $4^n j<1$. This gives a legitimate terminal readout $G$
for the support problem, even if the formal tie losses on other
outputs have either sign. Its two diagonal blocks agree, giving
$Gf=(0,q)$.

\topic{The smaller spectral component.}
Let $D=x+y$ at the entrance, $X=(x,y)^\top$, and let $J^{(h)}=M^h X$
be the actual live output. The left Perron vector
$u^\top=((17+3\sqrt{17})/34,2\sqrt{17}/17)$ has both entries in
$[1/3,1]$. Since $J^{(h)}_2\le J^{(h)}_1\le4J^{(h)}_2$ by
\eqref{eq:cycle}, for either coordinate
\[
 \sigma^hD\le 3u^\top J^{(h)}\le15J_i^{(h)}.
\]
Subtract $\sigma^h\{pe+(\pi+h\Gamma p)f\}$ from the full output.
The expansion in \eqref{eq:offset}, before subtracting the shear,
gives the exact residuals
\[
 \Delta J=\nu^h Q_0 X,\qquad
 \Delta S=\nu^h(Q_0W-C_0X)+h\nu^{h-1}Q_0NQ_0X .
\]
The matrices and $\nu>0$ are fixed, and $0\le W\le TX$.
Thus for a common constant $K$,
\[
 |\Delta J_i|\le A J^{(h)}_i,\quad
 |\Delta S_i|\le C' J^{(h)}_i,\quad
 A=K\rho^h,\quad C'=K(T+h+1)\rho^h .
\]
Both errors vanish on the reference. These inequalities also hold
if $D=0$.

\topic{Propagation to the observation.}
If the two relative errors at the preceding visible coordinates
are bounded by $A,B$, the next visible tie satisfies
\[
 |P\Delta J|\le AJ',\qquad
 |P\Delta S+(P-Q)\Delta J|
 \le BPJ+A(PJ+QJ)\le(B+2A)J'.
\]
Visibility and all weights on the right refer to the original
trajectory. The perturbed trajectory need not obey a sign test.
After $n$ dates the difference of the readings at price $R$ is at
most $(C'+(2n+|R|)A)j=O(R^2\e^{-R/c}\rho^h)$, since $h,n\le T=O(R)$
and $j=O(Rt_0)$. The projected reading is
$\sigma^h\{p s_e+\pi q+(h\Gamma-R)pq\}$. This proves the bound.
\done
\subsection{Composition at a moving offset}
If $p=0$, positivity of $u$ and $0\le W\le TX$ give
$X=W=0$. If $q=0$, then $Gf=(0,0)$ and $s_e\le0$.
Indeed a zero shared coordinate of $e$ has zero split value,
and nonpositivity there persists under formal ties since $PJ=0$
forces $P$ to read only zero shared coordinates and the bonus
is $-QJ\le0$. Neither case can yield positive projected excess.

For $p,q>0$ write $l=\pi/p$ and $r=s_e/q$.
The error after multiplication by $R\e^{R/c}/T$ is bounded by
a polynomial in $R$ times $(\nu/\sigma)^{a_0 R/(\ln R)^2}$, hence is $o(1/R)$ and tends to
zero. Since $\e^{R/c}\sigma^h=\e^{z/c}\sigma^{h-N}$ and
$R/T\to1/\lambda$, it suffices to bound
\[
 \sigma^k p q(l+r+k\Gamma-z),\qquad k=h-N .
\]
The integer $k$ may drift with $R$. We bound this expression
simultaneously for all integers and every pair of finite ends,
without taking a limit in $k$ or fixing either end along a subsequence.

Appendices~\ref{sec:support} and~\ref{sec:witness} prove the two inequalities
\begin{equation}\label{eq:halves13}
 \frac{p}{p_*}(t+l-l_*)\le F(t),\qquad
 \frac{q}{q_*}(t+r-r_*)\le F(t)
 \qquad(t\in\mathrm R).
\end{equation}
Put $t=b-z$, $u=l-l_*$. Apply the second inequality at
$t+u+k\Gamma$ and cancel $\sigma^k$ by periodic scaling.
After division by $p_*q_*=a$ it remains to bound
$(p/p_*)F(t+u)$. For every translated line, the first inequality
and \eqref{eq:comp13} give
\[
 (p/p_*)m_i\sigma^d(t+u+d_i+d\Gamma)
 \le m_i\sigma^d F(t+d_i+d\Gamma)
 =m_i F(t+d_i)\le F(t).
\]
Put $\epsilon_R=\ln R/R$. Since $R/T=\lambda^{-1}+O(\epsilon_R)$,
the preceding bound and the cutoff estimate imply, with fixed $C>0$,
\[
 (1-C\epsilon_R)\EE(R)\le
 \frac{R}{T}\,\e^{z/c} a F(b-z)+o(1/R)
 =P(z)+O(\epsilon_R).
\]
Here $z$ ranges over one bounded interval. Divide by the positive
factor on the left, using boundedness of $P$ and $P(z)=P(R)$.
Together with \eqref{eq:attainlower} this proves
\eqref{eq:excessrate}. In particular $A_3(R)\asymp t_0/R$ follows
at this point. Retrospectively $j\le T A_3(R-1)=O(t_0)$ for the
selected word. Only the weaker bound $O(Rt_0)$ was used above.

\section{From excess to a fixed horizon}\label{sec:price}

The positive part in $A_3$ permits arbitrarily small shared
cost. The ratio problem instead requires at least one unit. We
prove that two neighboring lines of the envelope give the required
mixture, up to a vanishing adjustment for integer repetitions.

\begin{proposition}[Finite-horizon transfer]\label{prop:transfer}
Let $r>0$ solve $T=(r/c)\exp(r/c)$. Then
\[
 D_3(T)=r+Q(r)+O(\ln r/r).
\]
\end{proposition}
\proof Write $r=N\Gamma+y$ with $0\le y<\Gamma$ and define
\[
 L_y(x)=c^{-1}\e^{-x/c}P(y+x)
       =\frac{a}{\lambda c}\e^{y/c}F(b-y-x).
\]
It is convex, being a supremum of affine lines by
\eqref{eq:comp13}. The minimum of $x+L_y(x)$ is $Q(y)$.
All minimizers lie in a common compact interval, since $P$ has
strictly positive minimum and finite maximum. The definition of
$A_3$ gives $D_3(T)\le r+x+T A_3(r+x)$ on this interval for large $T$.
By \eqref{eq:excessrate}, uniformly there,
\[
 T A_3(r+x)=\frac r{r+x}
 \left(L_y(x)+O(\ln r/r)\right).
\]
Minimization gives the upper bound.

For the lower bound take a minimizing corner. If the objective is
flat on a segment, use either endpoint. On the above compact interval
only finitely many translates of the twelve lines can be active,
uniformly in $y$. Indeed the integer shifts of the argument into
$[0,\Gamma]$ are bounded there. The active lines of $L_y$ are of
the form $Z-Yx$ with
\[
 Y=\frac{a}{\lambda c}\e^{y/c}m_i\sigma^d,\qquad
 Z=Y(b-y+d_i+d\Gamma),\qquad d\in\mathrm Z.
\]
The two adjacent slopes bracket $-1$. Therefore a convex mixture
of these lines has mean $Y=1$ and mean $Z=Q(y)$. A zero weight is
allowed. For each line use \eqref{eq:attain} with $k=N+d$. If the
resulting block has length $n$, shared cost $j$ and split cost $s$,
then
\begin{equation}\label{eq:mixrates}
 \frac Tn j=Y+O(\ln r/r),\qquad
 \frac Tn(s-rj)=Z+O(\ln r/r).
\end{equation}
In the second estimate the potentially large drift cancels
\emph{before} taking errors, since $k\Gamma-r=d\Gamma-y$ is bounded.
For clarity, if $|x|\le B$ then any shift $d$ used to reduce
$b-y-x$ to $[0,\Gamma]$ has $|d|\le2+(|b|+B)/\Gamma$.
Thus one can take the largest error constant in \eqref{eq:attain}
over a fixed finite set of $(i,d)$. Convex averaging never enlarges
that constant. This includes a phase switch where one weight is
zero or either end of a flat segment may be selected. No division
by a distance to the switch is involved.

To ensure feasibility, choose one additional translate of a fixed
line with $d$ sufficiently negative that $Y\ge 2$ for every
$0\le y<\Gamma$. Both coordinates of this extra line remain bounded
independently of $T$. Assign it a fraction $C\ln r/r$ of the total
time, shrinking the other fractions proportionally. If a time fraction
is $\theta$, take $\lfloor\theta T/n\rfloor$ copies. The rounding
cost in both coordinates is $O(r/T)$ by \eqref{eq:mixrates}.
For sufficiently large fixed $C$ the total shared cost lies in
$[1,1+O(\ln r/r)]$, and the total split cost minus $r$ times the
shared cost is $Q(y)+O(\ln r/r)$.

Here is the exact addition rule. Duplicate the observed output menu
at the last update of each block in all states. This preserves the
diameter caps and makes both outputs constant. Adding a constant to
either initial vector adds it to its own output at every subsequent
date. Thus the observations of the blocks add, and a common
zero-loss row fills any unused dates without changing the two
constant vectors. Shorter state sets can be padded with duplicates.
Dividing the centered excess by the total shared cost proves the
lower bound. \done

Finally $r=g(T)+O(\ln\ln T/\ln T)$ by substituting
$\ln T-\ln\ln T$ into $w+\ln w=\ln T$ and using the derivative
bound $1+1/w\ge1$. The function $Q$ is Lipschitz on the circle.
For example, in \eqref{eq:pq} the optimizing difference $x-y$
stays bounded, so one can compare nearby $y$ at the same minimizing
$x$ in both directions. This proves \eqref{eq:ratiorate}. For every
real $y$, taking horizons nearest to
$((N\Gamma+y)/c)\exp((N\Gamma+y)/c)$ gives phase tending to $y$
modulo $\Gamma$. Hence each extreme value is a subsequential limit
along integer horizons.

\subsection{When the floor varies with the horizon}
The mixture proof separates two roles of time. The ratio $H=T/j_0$
is the number of available dates per required unit of shared cost.
The physical horizon $T$ still determines how many whole copies fit.
The distinction becomes important as $j_0$ decreases.

\begin{corollary}[Moving floors]\label{cor:profilefloor}
Let $0<j_0\le T$, $H=T/j_0\to\infty$ and $\ln H=o(T)$. Then
\[
 D_3(T;j_0)=g(H)+Q(g(H))+
 O\!\left(\frac{\ln\ln H}{\ln H}+\frac{\ln H}{T}\right).
\]
\end{corollary}
\proof Choose $r$ by $H=(r/c)\exp(r/c)$. The upper comparison becomes
$D_3(T;j_0)\le r+x+H A_3(r+x)$ for bounded $x$ and large $H$.
In the lower comparison use the same minimizing corner and weights,
now with $y=r\bmod\Gamma$. Measure both the shared cost and the
centered excess in units of $j_0$. Thus the left sides in
\eqref{eq:mixrates} become $(H/n)j$ and $(H/n)(s-rj)$,
with the same errors and bounded target values. Each block still
takes $n=O(r)$ physical dates. Rounding a fraction $\theta$ to
$\lfloor\theta T/n\rfloor$ copies costs $O(n/T)=O(r/T)$ in each
normalized coordinate. Assign a fraction $C(\ln r/r+r/T)$ to the
extra line with $Y\ge2$. This fraction vanishes, and for sufficiently
large $C$ it secures the floor. The centered excess divided by the
shared cost is then $Q(r)+O(\ln r/r+r/T)$. Inverting the equation for
$r$ and using the Lipschitz bound completes the proof. \done

For example, a floor $j_0=T^{-p}$ with fixed $p\ge0$ moves the
argument of $Q$ to $c((1+p)\ln T-\ln\ln T-\ln(1+p))$. The period
in this argument stays fixed.

\section{Extrema and least period}\label{sec:ext}
Figure~\ref{fig:profiles13} suggests that the two troughs have
different shapes. The reason is the minimization over prices. Between
consecutive changes of active line the price objective is affine in the
price variable, so an endpoint always suffices. Keeping that endpoint
fixed while the horizon phase changes produces a smooth arc.

Write $\RR(T)=D_3(T)-g(T)$, $M_P=\max P$ and $M_Q=\max Q$.
\begin{theorem}[Dual profile and extrema]\label{th:trough13}
Let $\mathcal X=\{b-t_i'+k\Gamma:1\le i\le11,\ k\in\mathrm Z\}$.
The ratio profile is
\[
 Q(y)=\min_{x\in\mathcal X}
 \{x-y+\e^{(y-x)/c}P(x)/c\}.
\]
It has eleven smooth arcs per period. Set
\[
 t_\circ=\frac{7193+13655\sqrt{17}}{117776},\qquad
 z_\circ=b-t_\circ-\Gamma .
\]
Then
\begin{align*}
 m_P=\liminf_{R\to\infty}\EE(R)
 &=\lambda^{-1}a\,\e^{(b-t_\circ)/c}
      \alpha^5\sigma^{-2}(t_\circ+5\Delta-2\Gamma),\\
 m_Q=\liminf_{T\to\infty}\RR(T)&=c\{1+\ln(m_P/c^2)\}.
\end{align*}
The minimizing phases are unique modulo $\Gamma$, represented by
$z_\circ$ and $y_\circ=z_\circ+c-m_Q$ in $[0,\Gamma)$.
The respective maxima are
\[
 M_P=\lambda^{-1}ca\exp(b/c-1),\qquad M_Q=b+c\ln(a\ell/3)
\]
at phases $z_*=b-c-\Gamma$ and $y_*=z_*+c-M_Q$
modulo $\Gamma$. The amplitudes are $M_P-m_P$ and $c\ln(M_P/m_P)$.
\end{theorem}
\proof By \eqref{eq:pq} the minimum over all real $x$
gives $Q$. Between successive points of $\mathcal X$,
$\e^{-x/c}P(x)$ is affine, and the objective tends to infinity at
both ends of the real line. Hence an endpoint suffices. At any
corner write $-s_-,-s_+$ for the two slopes of
$\e^{-x/c}P(x)$, with $s_->s_+>0$. By convexity that corner
minimizes exactly when
$c/s_-\le\e^{y/c}\le c/s_+$. This gives one nonempty arc per
corner. At a switch the minimizing $x$ changes between distinct
endpoints $x_1<x_2$. If $H_x(y)$ denotes the displayed
objective, then $H_x'(y)=-1+\e^{(y-x)/c}P(x)/c^2$.
At a switch $H_{x_1}'(y)-H_{x_2}'(y)=(x_2-x_1)/c>0$ by
equality of the two values. Each switch is therefore genuine.

The node comparison in Section~\ref{sec:env}
gives $t_\circ=t_3'$ uniquely. On each open piece a positive
exponential times an affine function has no interior minimum.
For each $x$, minimization in $y$ gives
$y=x+c-c(1+\ln(P(x)/c^2))$ uniquely, and minimum
$c(1+\ln(P(x)/c^2))$. This is increasing in $P(x)$.
This gives the stated minima and minimizing phases.

The height comparison of Section~\ref{sec:env} gives
$M_P=M_0$ and the unique maximizing phase $x_*=b-c$ modulo
$\Gamma$. Put $H=c(1+\ln(M_0/c^2))$. In the minimum over \emph{all}
real $x$ use $x=y+H-c$. This gives $Q(y)\le H$, with equality
possible only if $x$ maximizes $P$. Conversely, take
$y=x_*+c-H$. Since $P$ is smooth at $x_*$ and $P'(x_*)=0$,
the derivative in $x$ of the objective vanishes there. Convexity
gives the global minimum in $x$, hence $Q(y)=H$. The maximizing
class of each profile is unique, so neither admits a smaller
positive period. The formula for the second amplitude follows.
\done
\begin{table}[ht]
\centering
\caption{Certified enclosures. Each row is an open interval.
The two phase coordinates use the same period.}\label{tab:peak12}
\smallskip
\begin{tabular}{@{}lrr@{}}\toprule
Quantity & Lower endpoint & Upper endpoint\\\midrule
$\max P$ & 4.905408892704591 & 4.905408892704592\\
$\max Q$ & 2.458248772712094 & 2.458248772712095\\
$z_*$ & 1.756263147959696 & 1.756263147959697\\
$y_*$ & 0.126936654772985 & 0.126936654772986\\
$\Gamma$ & 2.189366093740916 & 2.189366093740917\\\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Open rational enclosures for the unrestricted troughs,
amplitudes and minimizing phases.}\label{tab:low13}
\smallskip
\begin{tabular}{@{}lrr@{}}\toprule
Quantity & Lower endpoint & Upper endpoint\\\midrule
$m_P$&4.722833451602557&4.722833451602558\\
$m_Q$&2.426808144435839&2.426808144435840\\
$M_P-m_P$&0.182575441102033&0.182575441102034\\
$M_Q-m_Q$&0.031440628276254&0.031440628276255\\
$z_\circ$&2.046077227870479&2.046077227870480\\
$y_\circ$&0.448191362960023&0.448191362960024\\
\bottomrule\end{tabular}
\end{table}

The numerical comparisons in Table~\ref{tab:low13} use rational
logarithm enclosures. For the two excess heights we first certify
logarithms, then compare them with logarithms of proposed rational
endpoints on a $10^{-30}$ grid before taking differences. The
decimal proposals have no role in the inequalities.

\section{The critical floor and exact saturation}\label{sec:floors}
At an exponentially small floor, a single block can take a positive
fraction of the entire horizon. The rounding error in
Corollary~\ref{cor:profilefloor} need no longer vanish. Two distinct
thresholds arise. The first determines when the centered error stays
bounded. The second determines when every date can contribute a full
unit to the ratio.

\subsection{The time needed to set a record}
A record set unusually early must be small. We make this statement
precise using the score estimate in Appendix~\ref{sec:invariant}.
\begin{lemma}[Early records]\label{lem:early}
For some $C,\delta>0$, all sufficiently large $R$ and every physical
horizon $T$,
\[
 \Omega_T\le C\exp\{-R/c-\delta(R-\Gamma T/3)\}.
\]
\end{lemma}
\proof Suppose the record increases by $\gamma_n>0$ at date $n$.
By \eqref{eq:jump} one coordinate at date $n-1$ has score
$Z_{\rm start}\ge2\gamma_n/\psi(R-1)$ at slope $R-1$.
Trace the path of Appendix~\ref{sec:invariant} backwards until the
slope is below 20. There are at most $n-1$ steps, since the initial
board has no positive score. Let $m$ count the steps outside the three
undiscounted cycle edges. Put $B_1\ge1$ above the absolute size of
every possible one-step slope change, a finite list.
The other steps form at most $m+1$ runs. Every full triple in a run
decreases the slope by $\Gamma$ and at most two steps are left in
each run. Hence
\[
 R-21\le \Gamma n/3+B_1(3m+2).
\]
With $a$ the local rank constant of \eqref{eq:rank}, that inequality
gives $Z_{\rm start}\le\exp(4a-am/2)$. Since
$\psi(R-1)=O(\e^{-R/c})$, substitution gives
$\gamma_n\le C_1\exp\{-R/c-\delta(R-\Gamma n/3)\}$ with
$\delta=a/(6B_1)$. Summing backwards from $T$ costs only the geometric
factor $(1-\exp(-\delta\Gamma/3))^{-1}$. \done

\subsection{The boundary of the logarithmic estimate}

\begin{corollary}[Critical shared floor]\label{cor:vanishing}
Let $T\to\infty$, $0<j_0\le T$ and $H=T/j_0\to\infty$. Then
\begin{equation}\label{eq:criticalfloor}
 D_3(T;j_0)=g(H)+O(1)
 \quad\Longleftrightarrow\quad
 \liminf_{T\to\infty} j_0\,\e^{\ell T/3}>0.
\end{equation}
More precisely, let $d=\ln(1/j_0)-\ell T/3$. When $d\to+\infty$,
$g(H)-D_3(T;j_0)=\Theta(d)$.
\end{corollary}

\proof For an observation with shared cost $j\ge j_0$ the excess
bound gives $s/j\le R+H A_3(R)$. Taking $R=g(H)$ proves the
upper estimate $g(H)+O(1)$ throughout. For sufficiency, suppose
$j_0\e^{\ell T/3}$ is bounded below by a positive constant.
Then $\ln H\le\ell T/3+\ln T+O(1)$. Since $x-\ln x$ is
increasing for $x>1$, substitution gives
\[
 \ln H-\ln\ln H\le\ell T/3+O(1).
\]

Use the bare block \eqref{eq:bare}, with $a_0=1/\sqrt{17}$.
Its overhead is one date even when the block almost fills the horizon.
Choose
$k=\lfloor(\ln H-\ln\ln H)/\ell\rfloor-b_0$ for a sufficiently
large fixed positive integer $b_0$. Then $n_k=3k+O(1)\le T$,
$n_k\le4\ln H/\ell$ and
$j_k\ge(a_0/2)\e^{\ell b_0}(\ln H)/H$ eventually. The full copies supply
\[
 \lfloor T/n_k\rfloor j_k\ge
 \frac{a_0\ell\e^{\ell b_0}}{16}\frac{T}{H}.
\]
Here we used $\lfloor x\rfloor\ge x/2$ for $x\ge1$. Increase $b_0$
once so that the coefficient is at least one. The shared floor is
met. Exact replication and zero-loss padding preserve the ratio
$k\Gamma+O(1)=g(H)+O(1)$.

For the reverse direction consider any subsequence on which $d\ge0$.
The floor $\e^{-\ell T/3}$ just treated gives
$D_3(T;j_0)\ge\Gamma T/3-O(1)$ by monotonicity. For the upper
bound let $c'=(1/c+\delta)^{-1}<c$ with $\delta$ from
Lemma~\ref{lem:early}. Set $R=\Gamma T/3+c'd$. Then
\[
 -R/c-\delta(R-\Gamma T/3)=-\ell T/3-d=\ln j_0 .
\]
Consequently $s-Rj\le Cj_0$ and $D_3(T;j_0)\le\Gamma T/3+c'd+C$. Moreover

\[
 g(H)=\Gamma T/3+cd-c\ln\left(\frac{\ell}{3}
                           +\frac{\ln T+d}{T}\right).
\]
The deficit is consequently at most $cd+O(1)$ and at least
$(c-c')d-c\ln(1+d/T)-O(1)$. The logarithm is $o(d)$ when
$d\to+\infty$. This proves the stated order and necessity, since
failure of the positive lower limit gives such a subsequence. \done

For example, if $j_0=\e^{-\beta T}$ with $0<\beta\le\ell/3$, then
$D_3(T;j_0)=c\beta T+O_\beta(1)$. Beyond this range the corollary
quantifies the loss relative to $g(H)$ but leaves the precise linear coefficient open until the saturation regime below.

\subsection{The largest possible finite-horizon ratio}
\begin{proposition}[Exact saturation]\label{prop:sat}
For $T\ge1$ and $0<j_0\le T$,

\begin{equation}\label{eq:saturation}
 D_3(T;j_0)=T \quad\Longleftrightarrow\quad j_0\le4^{1-T}.
\end{equation}

\end{proposition}
\proof First note that $S_n\le nJ_n$ componentwise. Indeed,
if $l$ is the largest loss and $p$ maximizes split continuation,
the induction step at a given state reads
\[
 S_{n+1}=l+pS_n\le l+n pJ_n\le(n+1)J_{n+1}.
\]
Both $l$ and $pJ_n$ are bounded by $J_{n+1}$, by nonnegativity.
We claim that equality at positive shared cost forces
$J_n\le4^{1-n}$ at the state in question. This holds at $n=1$.
In an equality step with $n\ge1$ we need $l=pJ_n=J_{n+1}$, and
$S_n=nJ_n$ on the support of $p$. The row $q$ paired with $l$
must satisfy $qJ_n=0$. Thus $p$ puts at most $1/4$ on $\{J_n>0\}$
by the within-menu cap. Induction gives $J_{n+1}\le4^{-n}$.
The supremum at a fixed horizon is attained. Retain three forecasts
per menu, duplicating entries as needed. The caps and floor are
closed conditions on a compact product, the ratio is continuous
there, and there are only finitely many choices of state count
and initial state.

For attainment use two states H and L, with L free and absorbing.
At the first update pay one at H and move to L. Thereafter, writing
$j=J_n(\mathrm H)$, offer at H the two forecasts
\[
 (0,\tfrac14\delta_{\mathrm H}+\tfrac34\delta_{\mathrm L}),
 \qquad(j/4,\delta_{\mathrm L}),
\]
where $\delta$ denotes a point mass. Both caps hold. The shared
cost becomes $j/4$ and the split cost becomes $(j+S_n(\mathrm H))/4$.
Thus $J_T(\mathrm H)=4^{1-T}$ and $S_T(\mathrm H)=T J_T(\mathrm H)$.
\done

The two exponential rates differ. In the interval
$\ell/3<\beta<\ln4$, the floor $\e^{-\beta T}$ has already made the
second-order expression inaccurate by order $T$, yet it is still too
large for exact saturation at large $T$.

\clearpage
\section{Interpretation and limitations}\label{sec:closing}
The discrepancy in the opening example came from evaluating one row
for its immediate loss and another for its continuation. The main
result quantifies the worst possible accumulation of that discrepancy.
Counting only the exponential decay of shared cost predicts $c\ln T$.
Accounting for the time spent repeating blocks to reach the unit floor
subtracts $c\ln\ln T$, up to bounded error. Removing the floor entirely
would instead allow a ratio of $T$ by Proposition~\ref{prop:sat}.

The integer constraint survives optimization over every date. The
best uninterrupted run alone would miss the short changes of pattern
immediately before the final reading. Those changes supply genuine
additional arcs. Yet they do not fill the gap between the extrema.
The amplitude of the ratio residual is about $0.03144$, and the
minimizer of that residual occurs strictly inside a smooth arc.

The two error estimates are asymptotic. The constants in the order
symbols are not calibrated for use at a particular forecast horizon.
The proof uses a three-state reduction and both specified diameters.
It gives no classification for four states, other diameter pairs,
stationary menus or changes in the policy selected by a decision
maker. Whether either remainder rate is sharp remains open here.

\subsection*{How the appendix proofs fit together}
For the second-order estimate, start with the coordinate bound in
Appendix~A and follow the comparison in Appendix~B. For the exact
oscillation there are two questions to check. The first is whether
one can cut a schedule at a genuine repeated block. The second is
whether the pieces outside the cut can improve the claimed profile.
The proof of the first uses the equality cases in Appendix~A.
The proof of the second uses a different finite list.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Question & Decisive step & Where it is used\\\midrule
How large is one increase? & Appendix A, \eqref{eq:jump} & Sections~\ref{sec:order} and \ref{sec:floors}\\
How large is a full window? & Appendix B, \eqref{eq:maximum} & Proposition~\ref{prop:window}\\
Where is the repeated block? & Appendix C, Theorem~\ref{th:phase8} & Section~\ref{sec:cut}\\
What can either end contribute? & Appendix D, \eqref{eq:joint13} & Equation~\eqref{eq:halves13}\\
Why do finite tests suffice? & Appendix E, E.2--E.3 & Both bounds in \eqref{eq:joint13}\\
\bottomrule
\end{tabular}
\end{center}
\subsection*{Verification and use of generative artificial intelligence}
The argument combines analytic estimates with finite certificates.
Appendix~\ref{sec:witness} identifies the calculations and their inputs.
The analytic implications, including selection of the repeated block
and the moving-floor estimates, require mathematical review. The
article makes no claim of end-to-end proof-assistant verification.

OpenAI GPT-6 in Codex assisted with the mathematical arguments,
software, drafting and revision. Google Co-Scientist suggested early
constructions. Gemini Neon and Claude Opus 5.6 Extra separately
challenged an earlier version of the periodic argument, taking the
finite comparisons and the order estimate as inputs. Neither reviewed
this combined article or executed the certificates.
\clearpage
\markboth{References}{References}
\phantomsection\label{sec:refs}\pdfbookmark[1]{References}{refs}

\startappendices
\section{Controlling a record increase}\label{sec:invariant}
\guide{One estimate serves two purposes. It bounds the increase possible
on any one date, and it lets us trace a large increase back to an
earlier state. Appendix~B uses the bound. Appendix~C uses the trace.}

\subsection{Two recursions with the same upper estimates}
Duplicate states if necessary to work with three coordinates. For a
physical output let $p$ maximize split continuation and let $q$ accompany
the largest loss $l$. Nonnegativity of losses gives
\begin{equation}\label{eq:repaired}
 J'\ge pJ,\quad J'\ge l+qJ,\quad S'=l+pS,\quad 0\le l\le1 .
\end{equation}
Also $J'\le1+\max_v vJ$, where the maximum uses all rows on that date.
Both physical spans stay at most two by induction, since a span $X$
becomes at most $1+X/2$.

In the second recursion freeze these rows from the physical trajectory
and, for each output separately, put
\begin{equation}\label{eq:shadow}
 j'=pj,\qquad s'=ps+(p-q)j.
\end{equation}
We start this comparison at an arbitrary physical date with the current
physical vectors and record. Its shared span contracts by a factor at
most $1/2$ per step. Its split coordinates can be negative. For either
recursion, update the record by $w'=\max(w,\max_i(s'_i-Rj'_i))$.
The calculations below also apply to the repaired schedules in
Appendix~\ref{sec:eight}, which satisfy \eqref{eq:repaired} and the same
shared upper bound.

\subsection{Centering at the running maximum}

Fix $R\ge1$ for the upper proof. Define the running record
\[
 \Omega_n=\max\bigl(\{0\}\cup\{S_j(i)-RJ_j(i):0\le j\le n,\ i\in E\}\bigr).
\]
For a generic pair of vectors $(j,s)$ with current record $w$, write
\[
 m=\min_i j_i,\quad x_i=j_i-m,\quad u_i=s_i-w-Rm,\quad
 e_i=u_i-Rx_i=s_i-w-Rj_i .
\]
Thus $e_i\le0$. We call $x_i$ the centered shared mass and $e_i$ the
excess relative to the record. Subtracting the baseline leaves the excess
unchanged. Increasing the record decreases all excesses by the same amount.
Sort each input and each output by shared mass, breaking ties
consistently at each date. We retain the top two coordinates
and call the omitted minimum the reference. For a continuation row
$p$ and its paired loss row $q$ we need a two-coordinate bound.

Write $X,Y$ for the two retained masses in decreasing order and $U,V$
for the corresponding centered split values. An omitted
minimum has centered split value at most zero. For a row $p$ write
$A_p,B_p$ for its probabilities on the first two positions. Across all
rows of the date, including those used for loss and continuation as well as every other row of the physical menus, let

\[
 \underline A=\inf_p A_p,\qquad \underline C=\inf_p(A_p+B_p),\qquad
 \mu=\underline A(X-Y)+\underline CY,\qquad d=m+\mu .
\]
The two infima can come from different rows. For each $p$, both event
probabilities are within $1/2$ of their infima. Consequently
\begin{equation}\label{eq:residual}
 0\le pj-d=(A_p-\underline A)(X-Y)+(A_p+B_p-\underline C)Y\le X/2 .
\end{equation}
Choose $0\le a\le A_p$, $0\le b\le B_p$, $a+b\le1/2$ so that
$pj-d=aX+bY$. If $B_p\ge \underline C-\underline A$, take
$(a,b)=(A_p-\underline A,B_p-\underline C+\underline A)$. Otherwise take $b=0$ and
$a=(pj-d)/X$ for $X>0$, or zero for $X=0$. The latter choice satisfies
$a\le A_p$ by the strict case assumption. Since $U\le RX$, $V\le RY$,
removing mass of shared value $\mu$ costs at most $R\mu$ in centered split
value. Hence $ps-w-Rd\le aU+bV$.

Write $\Delta=(p-q)j$. Equation~\eqref{eq:residual} gives
$\Delta\le aX+bY$. Within-menu variation gives $\Delta\le X/4$.
Define
\begin{equation}\label{eq:delta}
 \delta(a,b)=\min(a,1/4)(X-Y)+\min(a+b,1/4)Y .
\end{equation}
These bounds imply $\Delta\le\delta(a,b)$ when $a+b\le1/4$ or $a\ge1/4$.
In the remaining case $b>0$, so $a=A_p-\underline A$. Bound the difference
of the first probabilities by $a$ and that of the two-state probabilities
by $1/4$. This proves the same bound in the middle case.
With $\xi=j'-pj\ge0$, \eqref{eq:repaired} or \eqref{eq:shadow} gives
\begin{equation}\label{eq:pre}
 j'-d=aX+bY+\xi\le2,\qquad
 s'-w-Rd\le aU+bV+\delta(a,b)+\xi .
\end{equation}
Here $j'-d\le2$ follows from $j'\le1+\max_p pj$ and
\eqref{eq:residual}. The provisional split value at left stays at
most two by induction. Indeed $s'-w-Rd\le1+aU+bV\le2$ and
the next minimum and record only reduce it.

For clarity, the last estimate uses the unit loss bound on a physical
step. In \eqref{eq:shadow} one has $\xi=0$ and instead
$s'-w-Rd\le 2(a+b)+X/4\le3/2$. Both arguments need only an upper bound
on the centered split values. In particular no positivity is assumed
for the signed recursion after it starts.

\subsection{The finite tests}\label{sec:cert}

A bound on the two coordinates separately need not reproduce itself
after taking a weighted average with a bonus. We therefore test additional
weighted averages. The list is chosen so that every updated test can be
bounded by earlier tests. The equality cases will identify a single
three-edge cycle.

Use the two-coordinate tests of Candler \cite{two,third}. For a probability
vector $v$ and offsets $h$ supported on its positive coordinates,
the test at intercept five is
\begin{equation}\label{eq:test}
 v^\top u+h^\top x\le B(v^\top x),\quad
 B(z)=5z-cz\ln z,\qquad B(0)=0.
\end{equation}
The following table gives all row vertices in units of one quarter.
The last row gives the corresponding scaled bonus \eqref{eq:delta}.
\begin{equation}\label{eq:vertices}
\begin{array}{c|rrrrrr}
 &O&h&l&H&M&L\\ \hline
 (4a,4b)&(0,0)&(1,0)&(0,1)&(2,0)&(1,1)&(0,2)\\
 4\delta &0&X&Y&X&X&Y
\end{array}
\end{equation}
Using these letters, form matrices $P,D$ by
choosing any two letters as rows. Use the probabilities $(a,b)$ in $P$
and the coefficients of $X,Y$ in $\delta$ in $D$.
For example $M$ gives $(1/4,1/4)$ in $P$ and $(1/4,0)$ in $D$.
For a fixed input order $(X,Y)$ the three cells have vertices
$(O,h,l)$, $(h,H,M)$ and $(h,M,L,l)$. The zero-slack output with maximal
split coordinates is $(Px,Pu+Dx)$. On each product of cells it depends
affinely on both rows. Thus an upper bound on affine readings at the ordered vertex pairs extends to the full cells.

An output test $(v,h)$ pulls back to $v'=P^\top v$,
$h'=D^\top v+P^\top h$. Let $r$ be the sum of the entries of $v'$.
For $r=0$ both vectors vanish, since $h$ is supported where $v$ is positive
and a zero probability row has no bonus. Otherwise the test on the input
is exactly the one for
\begin{equation}\label{eq:pull}
 \mathcal P_{ij}(v,h)=
 \left(v'/r,\ h'/r+c\ln(r)\,v'/r\right)
\end{equation}
when the row pair is $ij$. This follows by dividing $B(rz)$ by $r$.

Write $s=\sqrt{17}$ and $\zeta=-7/64$. Set
\[
 v_0=(1+s,\,7-s)^\top/8,\quad
 h_{0,1}=\zeta v_{0,1}-1/16+23s/272,\quad h_{0,2}=\zeta-h_{0,1}.
\]
Put $p_0=(v_0,h_0)$, $F_*=\mathcal P_{ML}$, $G_*=\mathcal P_{Ml}$,
$p_2=G_*p_0$, $p_1=G_*p_2$. The three scales are $(9+s)/32$,
$(7+s)/32$ and $1/2$, with product $\sigma$. Direct substitution using
$c\ln\sigma=-\Gamma$ gives $\mathcal P_{HM}p_1=p_0$.
Equivalently $M^\top v_0=\sigma v_0$ and
$N^\top v_0+M^\top h_0=\sigma(h_0+\Gamma v_0)$ for the matrices of
\eqref{eq:cycle}. The freedom to add a multiple of $v_0$ to $h_0$
accounts for the parameter $\zeta$.

Start with the coordinate test $((1,0)^\top,0)$ followed by
the twelve representatives
\[
 p_0,\ p_1,\ p_2,\ F_*p_0,\ F_*p_1,\ G_*p_1,\ F_*p_2,\
 F_*^2p_0,\ F_*^2p_1,\ F_*^2p_2,\ F_*^3p_0,\ F_*^3p_2.
\]
Insert the simultaneous coordinate swap of each test immediately
after that test, including the coordinate test. Number the resulting
26 tests consecutively from zero to match the supplied witnesses.
Every noncoordinate
entry has strictly positive mass on both coordinates.

Write $(\tilde v,\tilde h)$ for a normalized pullback.
The following facts are obtained by testing all $26\cdot36$ pairs.
For each of the 26 tests, on coordinates of positive weight, $|h_i/v_i|<10$ and $h_i/v_i<2$. For each
noncoordinate test, $h_i/v_i+c\ln v_i<-0.0319$.
There are 36 zero pullbacks, 24 identities (exact returns to a test)
and 876 strict comparisons. Of the strict comparisons, 432 use one
coordinate test and 444 use two tests. With $\epsilon=0.0005$ they give
\begin{equation}\label{eq:dom}
 \tilde v=\sum_i d_i v_i,\qquad
 \tilde h+\epsilon\tilde v
 \le\sum_i d_i\bigl(h_i-c\ln(d_i/b_i)v_i\bigr)
\end{equation}
componentwise, where $d_i,b_i>0$ and $\sum d_i=\sum b_i=1$.
Here $i$ indexes whole tests on the right. The file \texttt{tests/cases.csv}
gives the destination tests and $b_1$ for each mixture. The weights
$d_i$ follow by interpolation of the first mass entry. For identities
use one weight and $\epsilon=0$.

To reproduce these inequalities, store $h=h^0+c\ln(r_0)v$, multiplying
$r_0$ at each pullback by the new scale $r$ and starting at $r_0=1$.
The vectors $h^0,v$ and the scale lie in $\mathrm Q(\sqrt{17})$.
Check the closing identity with $c\ln\sigma=-\Gamma$.
For a pulled scale $\tilde r_0$ the remaining logarithms in
\eqref{eq:dom} have arguments $r_{0,i}b_i/(\tilde r_0d_i)$.
Reduce by powers of two to $1\le x\le2$. For $z=(x-1)/(x+1)$,
$2\sum_{k=0}^{39}z^{2k+1}/(2k+1)$ bounds $\ln x$ from below,
with error at most $2(1/3)^{81}/(81(1-1/9))$. The supplied verifier
uses outward rational bounds, including on $\ln2$ and $\sqrt{17}$.
The 26 double-zero cases are checked directly without stored rows.

\subsection{Selecting a path through the tests}\label{sec:recurring}

For real slope $L$ set
\[
 \psi(L)=c\exp((5-c-L)/c),\qquad
 Z=\pos{v^\top u+(h-Lv)^\top x}/\psi(L).
\]
Since $B(z)=\inf_L(Lz+\psi(L))$, \eqref{eq:test} is equivalent to $Z\le1$
for every slope. We prove this by induction for both recursions,
while deriving a stronger estimate for tracing the path. At the zero board $Z=0$. A signed window inherits every test at its starting date from the physical trajectory. If $L\le3$, then $x_i,u_i\le2$, $x_i\ge0$ imply
\[
 v^\top u+(h-Lv)^\top x\le2+2(3-L)\le \psi(L).
\]
The second bound uses $\psi(3)\ge B(1)-3=2$ and $-\psi'(L)=\psi(L)/c\ge2$
on this half-line.

First consider the provisional pair in \eqref{eq:pre} before
deducting the new record increase. At $L>3$ the slack coefficient
$v_i+h_i-Lv_i$ is nonpositive. Drop the slack, then decompose
the two residual rows into vertex pairs inside their respective
cells. Use a point mass whenever the pair is already a vertex pair.
Affinity and convexity of the positive part bound the
provisional score by the corresponding convex combination of
vertex scores. An identity of scale $r$ uses the earlier test at
slope $L+c\ln r$ with multiplier one, since $r \psi(L+c\ln r)=\psi(L)$.
For a strict comparison in \eqref{eq:dom} use the earlier slopes
\[
 L_i=L+c\ln r+c\ln(d_i/b_i)+\epsilon .
\]
The numerator is bounded by the sum of the earlier numerators with
weights $rd_i$. Since $rd_i \psi(L_i)/\psi(L)=b_i\exp(-\epsilon/c)$,
the resulting estimate is an average with a fixed discount.
A zero pullback has score zero. This proves the provisional bound
for all slopes.

After the record deduction the actual increase of the baseline
from $d$ to the new minimum belongs to $[0,\min_i(j'_i-d)]$,
where $i$ ranges over the two retained outputs. The interval
may be larger than needed. The numerator is affine in the shift,
and $u-Rx$ is unchanged, so either endpoint bounds it from above
when chosen to maximize it. At the second endpoint
the smaller coordinate contributes at most zero because the new record
is already deducted. A positive reading thus needs weight $p>0$ on the
larger coordinate $i$ and $L'=L-h_i/p<R$. Indeed after the deduction
$u\le Rx$ at every common baseline. Undoing the displacement at
$L'$ for this single coordinate only increases its numerator. We may
now undo the record deduction as well. Hence the score is bounded by
the provisional coordinate score at $L'$ times
\[
 p \psi(L')/\psi(L)=p\exp(h_i/(pc))\le1.
\]
For a coordinate test the zero endpoint therefore suffices. For a
noncoordinate test the displayed multiplier is strictly below one
by the axis bound. This finishes the induction. Whenever the displacement is zero, we
use the zero endpoint, including when the two endpoint scores agree.

For $L\ge20$ a replacement still has $L'>3$. We can therefore trace a
positive score to earlier scores using the preceding average. All
slope changes belong to a finite set. Any replacement or nonidentity
costs a factor at most $\exp(-\tau)$ for some fixed $\tau>0$.
The transition probabilities are the vertex weights times the
allocations $b_i$, with zero cases sent to score zero. Among the
24 identities the only cycle is
\[
 2\xrightarrow{Ml}6\xrightarrow{Ml}4\xrightarrow{HM}2.
\]
Assign rank four to tests $3,5,7$, three to $2,4,6$, two to
$8,9,14,15$, one to $10,11,16,17,20,21$, and zero elsewhere.
Inspection of the 24 rows marked \texttt{identity} shows that
each identity outside these three edges lowers rank by at least one.
For transparency, the following list groups all possible destinations
by source, keeping repeated destinations from different sources separate.
The ordered edge labels and the rank check are recorded in
\texttt{tests/verify\_rank.py} and the accompanying log.
\[
\begin{array}{c|ccccccc}
 \text{source}&2&3&4&5&6&7&8,9\\ \hline
 \text{destinations}&6,8&6,8&2,12,10&12,2,10&4,14&4,14&16
\end{array}
\]
The remaining edges send $10,11$ to $18$, $14,15$ to $20$,
$16,17$ to $22$ and $20,21$ to $24$.

Write $a=\tau/5$ and $W=Z\exp(-a\,\mathrm{rank})$. If $I$ marks
a step other than an undiscounted cycle edge, the average bound becomes
$W\le\mathrm E[\exp(-a I)W']$ since a discounted step can raise rank
by at most four. With $p=\mathrm E I$ and $\beta'=1-\exp(-a/2)$,
some positive-probability successor satisfies
\[
 W'\ge W\exp(aI/2+\beta' p).
\]
Otherwise averaging gives a contradiction
using $\mathrm E\exp(-aI/2)=1-\beta' p$ and
$(1-\beta' p)\exp(\beta' p)\le1$. Iteration from a positive
initial score gives $Z\ge Z_{\rm start}\exp(-4a)$ on the path and
\begin{equation}\label{eq:rank}
 (a/2)m+\beta'\sum p_j\le4a-\ln Z_{\rm start}.
\end{equation}
Here $m$ counts selected steps outside the three undiscounted edges,
and $p_j$ is the conditional probability of such a step at the $j$th
choice. In particular $W$ is nondecreasing backwards.
On an undiscounted cycle step the unique prescribed vertex pair has
probability $1-p_j$. The actual residual matrix is within $2p_j$
of this pair in entrywise sum norm, by convexity and the row mass
bound. In particular a selected cyclic step at distance at least
$1/16$ uses $p_j\ge1/32$, so there can be at most $32\sum p_j$
such steps. The actual distance is used to discard edges, never
as a per-step perturbation multiplied through a long product.
Each complete backwards turn decreases $L$ by $\Gamma$.

\topic{A preliminary bound without localization.}
Let $\gamma=\Omega_{n+1}-\Omega_n$. At any output,
subtract $R(j'-d)$ in \eqref{eq:pre}. Since $\delta(a,b)\le aX+bY$
and $(1-R)\xi\le0$, the two coordinate tests at slope $R-1$ give
\begin{equation}\label{eq:jump}
 \gamma\le\max_{\rm outputs}\pos{a(e_1+X)+b(e_2+Y)}
 \le \tfrac12\max(0,e_1+X,e_2+Y)
 \le \tfrac12 \psi(R-1).
\end{equation}
Indeed $a+b\le1/2$ and $e_i+x_i=u_i-(R-1)x_i$.
Sum over $T$ dates starting at zero. The estimate applies directly to every physical schedule, so division
by $T$ and a supremum give $A_3(R)\le \psi(R-1)/2=Ct_0$.
This proves the upper half of \eqref{eq:main} at every large price,
including $R-1$ with the corresponding exponential scale.

\clearpage
\section{A signed comparison over a finite window}\label{sec:shadow}
\guide{This appendix proves Proposition~\ref{prop:window}. We first compare
two paths that use exactly the same forecast rows. We then bound the
total record increase along the simpler path.}

\subsection{Keeping the physical choices fixed}
Write
\begin{equation}\label{eq:t}
 t=\exp((5-R)/c-1)=\e^{5/c-1}t_0 .
\end{equation}
For a centered mass $x>0$, its coordinate test \eqref{eq:test}
and the record inequality give
\[
 e_i\le\min\{0,(5-R)x-cx\ln x\}=\min\{0,cx(1-\ln(x/t))\}.
\]
At mass zero we use $e_i\le0$. All quantities in this appendix refer
to a single window. In particular $P,Q$ below denote matrices.

A physical step can introduce fresh loss at a state whose shared value
was very small. To bound the duration of that advantage, start at an arbitrary
physical date $n$ with $(j_0,s_0)=(J_n,S_n)$ and $w_0=\Omega_n$. At each
subsequent offset use \eqref{eq:shadow} with the two maximizers selected
on the \emph{physical} trajectory. Write $P,Q$ for the corresponding
stochastic matrices. They are frozen for the comparison, even if the signed
values would prefer a different forecast. Use the record update of
Appendix~\ref{sec:invariant} throughout this window.

\begin{lemma}[Cost of deleting slack]\label{lem:compare}
With $a_r=J_{n+r}-j_r$ one has
\[
 a_r\ge0,\qquad S_{n+r}-s_r\le r a_r \quad(r\ge0).
\]
In particular $\Omega_{n+r}\le w_r$ for $0\le r\le\lfloor R\rfloor$.
\end{lemma}

\proof Both differences vanish at offset zero. Suppress the physical
date subscript and let $\xi=J'-PJ\ge0$. The next shared difference is
$Pa_r+\xi$. The losses selected by $Q$ are bounded by $J'-QJ$. Hence
\[
 S'-s'\le rPa_r+(P-Q)a_r+\xi
        \le(r+1)(Pa_r+\xi).
\]
The last step uses $Qa_r\ge0$. Subtracting $R$ times the shared difference
gives the excess comparison through the stated endpoint. Taking maxima
over earlier dates gives the record comparison. \done

The signed value can actually be negative. Start a window from the attainable
seed $J=S=(1,0,0)$. Use singleton rows $(1/2,0,1/2),(0,0,1),(0,0,1)$
and losses $(0,1,0)$. The physical vectors become $(1/2,1,0)$, while both
companion vectors become $(1/2,0,0)$. Now offer every state two zero-loss
rows $p=(0,1,0)$ and $q=(1/4,3/4,0)$. The first maximizes physical
continuation and the second ties for maximum loss. Yet
$ps+(p-q)j=-1/8$. The sign allowance in Appendix~\ref{sec:invariant} is essential.

\subsection{What is left after the comparison}
At each offset sort afresh. Write $X_r=\spn(j_r)$, $Y_r$ for the second
centered mass and $e_{1,r},e_{2,r}$ for their excesses. Let
$D_r=w_{r+1}-w_r$. For probability rows,
$(p-q)j\le\TV(p,q)\spn(j)$, by subtracting the minimum and summing only
positive differences. Thus
\begin{equation}\label{eq:coarse}
 X_{r+1}\le X_r/2,\qquad 0\le D_r\le X_r/4 .
\end{equation}
For the second bound use $ps\le w_r+Rpj$. This is enough whenever the
initial span is already of order $t$. At an arbitrary starting date the
span can be as large as two, independently of $t$.

Drop the offset temporarily. For an output state put
$z'=j'-\min_i j'_i$ and $e'=s'-w'-Rj'$. The signed case of \eqref{eq:pre}
gives a residual row with
\begin{equation}\label{eq:small}
 0\le z'\le aX+bY,\qquad
 e'\le ae_1+be_2+\delta(a,b)-D_r\le ae_1+be_2+\delta(a,b).
\end{equation}
The pre-record upper bound $ae_1+be_2+\delta(a,b)$ also bounds $D_r$
for a state attaining a positive increase. The same inequality thus limits both the current jump
and the second coordinate available at the next date.

\subsection{One allowance for the whole window}\label{sec:window}

It is important that the largest centered mass can be large only at
the price of a negative excess. The next lemma uses that fact twice.
It makes the largest mass unprofitable now and limits how much it
can contribute to the second mass on later dates.

Choose a real number $q$ with $\exp(1/c)<q<4$, possible since
$c>0.82>1/\ln 4$ by \eqref{eq:coef}. In this section $q$
denotes a scalar base. Set
\[
 \varepsilon=c\ln q-1>0,\qquad
 \eta=\sqrt q/2<1,\qquad M_0=\exp(1+1/c).
\]
For $y>0$ and any real $u$ define $\Phi(y,u)=yq^{u/y}$, and put
$\Phi(0,u)=0$ for $u\le0$. At fixed mass the function increases with
excess. At fixed nonpositive excess it increases with mass, since its
derivative is $q^{u/y}(1-(u/y)\ln q)$. It is positively homogeneous
and subadditive. Indeed, for two positive masses use Jensen's
inequality for the exponential with weights proportional to the
masses. A zero mass contributes a nonpositive excess and can be dropped.

Recall the scale $t$ in \eqref{eq:t}. At any positive mass $x$,
the coordinate inequality above gives
\[
 \Phi(x,e_i)\le H(x):=q^ct(x/t)^{-\varepsilon}.
\]
Since we also have $\Phi(x,e_i)\le x$ and $H(\e t)=\e t$, it follows
that $\Phi_r:=\Phi(Y_r,e_{2,r})\le\e t$ at every offset, including the start
of an arbitrary window.

\begin{lemma}[Large span]\label{lem:large}
At any offset with $X_r>M_0t$ one has
\begin{equation}\label{eq:maximum}
 D_r\le q\Phi_r/4,\qquad \Phi_{r+1}\le\eta\bigl(\Phi_r+H(X_r)\bigr).
\end{equation}
\end{lemma}

\proof Suppress the offset. By the choice of $M_0$, $e_1+X<0$.
The bonus satisfies
\[
 \delta(a,b)\le\min(a,1/4)X+\min(b,1/4)Y.
\]
This follows by expanding \eqref{eq:delta} and using
$\min(a+b,1/4)-\min(a,1/4)\le\min(b,1/4)$.
In the bound for a positive jump in \eqref{eq:small}, the first
coordinate contributes at most zero. Hence such a jump requires
$Y>0$ and $e_2+Y>0$, and is bounded by $Y/4\le q \Phi_r/4$.

Now take the row supplying the next second coordinate. First increase
its mass to $aX+bY$ at the actual nonpositive excess. Then use
\eqref{eq:small} to increase that excess to its upper bound.
It is important to use this order because the upper bound can be
positive. When $aX+bY=0$ the upper bound is nonpositive and
$\Phi_{r+1}=0$. Otherwise, subadditivity gives
\begin{align*}
 \Phi_{r+1}
 &\le \Phi(aX+bY,ae_1+be_2+\delta(a,b))\\
 &\le \phi(a)\Phi(X,e_1)+\phi(b)\Phi(Y,e_2),
 \qquad \phi(v)=v q^{\min(1,1/(4v))}
\end{align*}
for positive weights, with $\phi(0)=0$. This splitting remains valid
at $Y=0$ because $e_2\le0$ there. On $[0,1/4]$ the function $\phi$
is linear. On $[1/4,1/2]$ it is convex, as follows from the convexity
of $\Phi(v,1/4)$. Its maximum on the two intervals is therefore
$\max(q/4,\sqrt q/2)=\eta$. This proves the second estimate. \done

\subsection{Proof of Proposition~\ref{prop:window}}
\proof Work with the signed comparison. By \eqref{eq:coarse}, the
offsets $0\le r<h$ with $X_r>M_0t$ form a prefix of length $k$.
If $k>0$, then $X_r\ge 2^{k-1-r}X_{k-1}$ there, whence
\[
 \sum_{r<k}H(X_r)\le\frac{q^c M_0^{-\varepsilon}}{1-2^{-\varepsilon}}t .
\]
For $k=0$ the sum is empty. Summing the second inequality of
\eqref{eq:maximum} and dropping $\Phi_k\ge0$ gives
\[
 (1-\eta)\sum_{r<k}\Phi_r\le \Phi_0+\eta\sum_{r<k}H(X_r)=O(t).
\]
The first inequality of \eqref{eq:maximum} now pays for all the jumps
in this prefix. If $k<h$, the remaining jumps sum to at most
$\sum_{j\ge0}2^{-j}X_k/4\le M_0t/2$ by \eqref{eq:coarse}.
Lemma~\ref{lem:compare} transfers the bound to the physical record. Since $t=\e^{5/c-1}t_0$, this proves the stated bound. \done

\clearpage
\section{Locating an exact repeated block}\label{sec:eight}
\guide{The aim is Theorem~\ref{th:phase8}. We select a near-maximizer
that has an exact run of turns late enough for Section~\ref{sec:cut}.
We need one such representative. The argument does not require that
every physical optimizer have the same menus.}

The proof has three reductions. First, quarter-grid rows suffice at
a fixed horizon. Second, overlapping shorter schedules localize the
search without losing the leading excess. Finally, a trace from one
substantial record increase locates an exact block. The price estimate
\eqref{eq:main} is already available from Section~\ref{sec:blocks}
and Appendix~\ref{sec:invariant}.

Write $\omega=\sigma^{1/3}$, so $\omega^{\lambda R}=t_0$.
Let $A_{\le L}(R)$ restrict \eqref{eq:A} to lengths at most $L$.

\subsection{An exact finite alphabet for the excess}\label{sec:gridseven}
\begin{theorem}[Quarter-grid reduction]\label{th:gridseven}
At fixed length and threshold the optimum of $s-Rj$ is attained over
a finite alphabet independent of both parameters. At each output use
two rows $p,q$ with entries in $\{0,1/4,1/2,3/4,1\}$, respecting both
caps, and one of the affine updates below.
\[
 \begin{array}{c|cc}
  &J'&S'\\ \hline
 \mathrm{unit}&1+qJ&1+pS\\
 \mathrm{tie}&pJ&pS+(p-q)J .
 \end{array}
\]
One can require $(p-q)J\ge0$ on every tie. Physical menus achieve
at least the terminal excess given by these formulas.
\end{theorem}
\proof Fix a physical trajectory and nonnegative weights $x,y$ for
$x^\top S-y^\top J$. At output $i$ choose a row $p$ maximizing split
continuation and a row $q$ carrying the largest loss $l$. Put
$d=(p-q)J$, $a=x_i$ and $b=y_i$. The contribution is at most
\[
 a(l+pS)-b\max(pJ,l+qJ)
 =apS-bpJ+al-b\pos{l-d}.
\]
If $a\ge b$, the last two terms are at most $a-b+bd$ since $l\le1$.
If $a<b$, they are at most $ad$ since $b\pos{l-d}\ge a(l-d)$.
These are the unit and tie bounds, respectively. The tie bound holds
even for $d<0$. At fixed input their sum over outputs is affine in the
six rows.

\topic{Simultaneous rounding.}
Pad to three states if necessary by adding unused input coordinates
and duplicating output menus. In a zero-sum triple the sum of the
positive coordinates equals the largest absolute coordinate.
Thus both variation caps are coordinatewise. Multiply all entries
by four and write the scaled rows as $m+z_r$, initially taking $m$
to be the column minima. Then
\[
 m\ge0,\qquad 0\le z_{rj}\le2,\qquad
 \sum_jz_{rj}=F=4-\sum_jm_j,\qquad |z_{rj}-z_{sj}|\le1
\]
with the last condition for paired rows $r,s$. Conversely these
relations suffice, even if $m$ is only a common lower bound.

Freeze every integral coordinate of $m,z$, and $F$ if integral.
Link paired entries in a column whenever their difference has
absolute value one. Move linked entries together. Both are integral
or both fractional. We exhibit a nonzero feasible direction of
either sign whenever some coordinate remains fractional.

If $F$ is fractional, decrease a fractional $m_j$ at unit speed.
Every row has a fractional entry. In each pair increase a linked
fractional couple at unit speed if one exists, and otherwise one
fractional singleton in each row. The common sum increases at unit
speed. If $F$ is integral but $m$ has a fractional coordinate, it
has at least two. Move two of them oppositely.

In the remaining case choose a pair with a fractional entry.
A moving singleton or linked couple has incidence column
$(1,0),(0,1)$ or $(1,1)$ in the two row sums. Move two equal
types oppositely if possible. If all three types occur, move one of
each with speeds $1,1,-1$, respectively. A single type occurring
once, or two distinct types each occurring once, would leave a row
with just one fractional entry, contrary to its integral sum.

All moved coordinates are fractional and unlinked inequalities are
strict. Take the two endpoints obtained by moving until a new
coordinate or $F$ becomes integral or a new link forms. They exist
by boundedness. The initial point lies on their segment. Retain
an endpoint with no smaller objective. Each move permanently adds
a frozen condition from a finite list, proving the joint rounding
claim. More explicitly there are 22 scalar quantities
($3+18+1$) to freeze and nine possible links. The number of frozen
quantities plus links strictly increases at each move. A link once
formed persists because both endpoints always move together, including
when they are fixed. Throughout, the common column term cancels
in every difference. The box on the residuals bounds differences
by two, and the links and inequalities for paired rows bound theirs
by one. These arguments are independent of which maximizing endpoint
is kept.

\topic{Transfer to and from menus.}
Hold the selected rows fixed and form matrices $P,Q$ with rows
$p,q$, respectively. The constant term is $\sum_i(x_i-y_i)_+$
and the preceding weights on $S,J$ are
\[
 P^\top x,\qquad P^\top(y-x)_+ + Q^\top\min(x,y).
\]
Both remain nonnegative. Iterating the bound to date zero gives
an affine grid word with at least the original support value.
The selected rows need not stay optimal at changed inputs.

Conversely, any affine word satisfies
$\spn(J')\le1+\spn(J)/2$ and hence $\spn(J)\le2$, so $|d|\le1/2$.
Replace $q$ by $p$ on each negative tie. This duplicates an
available row, preserves the entire shared trajectory and can
only increase subsequent split values. Use the physical menu
$(0,p),(l,q)$ with $l=1$ on a unit and $l=d$ on a tie after repair.
On a unit, $1+qJ\ge pJ$ since $d\le1/2$. On a repaired tie the
two shared values coincide and $0\le l=d\le1/2$. Thus the loss
limit holds and the shared maximum is the prescribed value on
either branch.
The split maximum is at least the prescribed value by induction.
Take $x$ to be the observed coordinate vector and $y=Rx$.
Thus a maximizing grid representative exists, without a restriction
on the rows of every maximizing physical menu. \done

In particular a repaired word is a word in which all tie losses
are nonnegative. At every output of such a word, with loss $l$,
the inequalities \eqref{eq:repaired} hold.

Its minimum shared value is nondecreasing, and
$0\le S_d\le dJ_d$ at every date $d$ by induction. Both spans
stay at most two by the cross-row cap. A positive excess needs $T>R$.

\subsection{Linear localization by overlapping schedules}\label{sec:linear}
A direct cut risks losing the continuation inherited from the first
part of a schedule. Instead we run two shorter schedules over the same
$d$ dates. The suffix starts from zero. The prefix stays alive during
the overlap to carry what the suffix is missing. Their shared costs
enter the comparison with opposite signs. This cancellation makes
the final error independent of $R$.
A restart at a fixed date need not use the original losses. We can
assign part of each loss to the suffix and retain the rest in a short
extension of the prefix. Both schedules may change their menus. This is
permitted because the comparison is between suprema over schedules.

\begin{theorem}[Linear localization]\label{th:linear}
For integers $L>d\ge1$ and $R\ge1$,
\[
 (L-d) A_3(R)\le L A_{\le L}(R)+2^{-d}.
\]
\end{theorem}
\proof Fix a trajectory of length $T$ and cut at $t$ with $T-t\ge d$.
For each suffix update let $q$ maximize split continuation, $p$ carry
maximal loss $l$, and $u$ maximize shared cost, state by state. Write
$J,S$ for the original inputs and $X,Y$ for the new suffix inputs,
initially zero for the latter. Set $e=J-X$. At a given output state
use the cap $C=J'-qe\ge qX$. Include $(0,q)$. For each of the
two selected actions $(b,v)$ at rows $p,u$, include an action with
shared value $\min(C,b+vX)$ on $X$. If $vX\le C$, keep the row
and use loss $\min(b,C-vX)$. Otherwise use loss zero and mix $q,v$
to attain $C$. Convex combinations within the original row set's
convex hull preserve both diameter bounds by convexity of total variation.
All losses lie in $[0,l]$.

The new shared maximum $X'$ is at most $C$ and at least
$\min(C,J'-ue)$. Thus
\[
 qe\le e'=J'-X'\le\max(qe,ue).
\]
In particular $e$ stays nonnegative and its span contracts by a factor
of at least two at each step. Let $\Delta$ be $l$ minus the largest
new loss. If $\Delta>0$, clipping at $p$ gives
$\Delta\le l+pX-C\le(q-p)e$, including when $pX>C$.
Hence at suffix step $s$,
\[
 0\le\Delta\le\tfrac14\spn(e)\le 2^{-s},
 \qquad Y'\ge l-\Delta+qY.
\]
Extend the original prefix by $d$ dates using $(0,q)$ and, only when
$\Delta>0$, $(\Delta,p)$. Its shared value $Z$ starts at $e=J_t$
and stays below $e$ since $\Delta+pe\le qe$ when the second action
is used. Its split value $W$ starts at $S_t$ and satisfies
$W'\ge\Delta+qW$. Consequently $S\le Y+W$ through the overlap.
At its end, componentwise,
\[
 S-Y-Re\le W-RZ\le(t+d)A_{\le t+d}(R).
\]
Afterwards $S'-Y'-Re'\le q(S-Y-Re)+\Delta$. Thus the maximum can
increase by at most $\sum_{s>d}2^{-s}=2^{-d}$ in total.
Writing $a_T$ for the fixed-length optimal excess per date gives
\[
 Ta_T\le (t+d)A_{\le t+d}(R)+(T-t)a_{T-t}+2^{-d}.
\]
For $T>L$ take $t=L-d$. Induction, starting with $T\le L$,
bounds $a_T$ by $(LA_{\le L}(R)+2^{-d})/(L-d)$. \done

\subsection{The interior of one significant increase}

Consider any repaired affine word with length $R<T\le\lceil R^2\rceil$
and positive terminal excess. Testing its physical realization at the
lower threshold $R-1$ gives $j\le s-(R-1)j\le T A_3(R-1)=O(R^2t_0)$ for the observed
shared value. Every earlier shared minimum is therefore $O(R^2t_0)$.

\begin{lemma}[Interior of a significant increase]\label{lem:core8}
Call an increase at date $n$ significant if it is at least $t_0/R^2$.
Then $n\ge\lambda R-O(\ln R)$. There are dates
$u=n-\lambda R+O(\ln R)$ and $v=n-O(\ln R)$ with $0\le u<v<n$
having the following properties.
\begin{enumerate}
\item In $[u,v]$ all but $O(\ln R)$ updates form $O(\ln R)$ runs
of the exact cyclic continuation matrices with a pure minimizing
row, in sorted coordinates. The minimizing pair of values at $v$
is copied from the minimizing pair at $u$ even as a formal affine
map on arbitrary input pairs.
\item At every cyclic test on the tracing path at date $i$ the
largest centered mass $X_i$ satisfies
$\ln X_i=-[R-(n-i)/\lambda]/c+O(\ln R)$.
\end{enumerate}
\end{lemma}
\proof If the record increases by $\gamma>0$ at date $n$, then
\eqref{eq:pre} gives
\[
 \gamma\le\max(0,e_1+X,e_2+Y)
\]
at the input. Indeed $\delta(a,b)\le aX+bY$ and
$(1-R)\xi\le0$. A coordinate score at price $R-1$ is thus at least
$a_1/R^2$ for a constant $a_1>0$, since $\psi(R-1)$ is proportional to
$t_0$. Trace the selected path from date $n-1$ until the price drops
below 20. It cannot reach date zero, where every score vanishes.
Section~\ref{sec:recurring} bounds every selected score below by
$a_2/R^2$, with $a_2>0$ fixed, and $m+\sum p_j=O(\ln R)$.
All but $O(\ln R)$ steps are therefore cyclic with distance below
$1/16$. These exceptions and the partial turns at the ends of runs give only
$O(\ln R)$ bounded price changes. Thus the price at date $i$ is
$L_i=R-(n-i)/\lambda+O(\ln R)$ and the bounded stopping overshoot
gives length $\lambda R+O(\ln R)$.

At each cyclic test write $w_i=v^\top x$ and
$q_i=w_i\exp((L_i-5)/c)$. From \eqref{eq:test},
\begin{equation}\label{eq:selmass}
 a_2/R^2\le Z_i\le\e q_i\ln(1/q_i)\le2\sqrt{q_i},
 \qquad a_2^2/(4R^4)\le q_i<1 .
\end{equation}
Both weights are bounded away from zero on the cycle. Thus
$w_i\asymp X_i$, proving the logarithmic estimate.
Delete noncycle edges and edges at distance at least $1/16$.
Discard also the first six updates in forward order of each remaining
run. The total deleted count is at most $K_0\ln R$ for a fixed $K_0$.
Trim an additional $H\ln R$ dates from both ends of the full path,
rounding up. On the retained edges we may require, for any fixed
$D>0$,
\[
 R^D t_0\le X_i\le R^{-D}
\]
at both ends and the preceding three dates within the run, by
choosing $H$ large after $D$. The lower bound holds, up to a constant,
for the smaller live mass at both ends. Indeed the three
preceding steps contain $HM$, giving both outputs at least $X/8$
above the old minimum since residual entries are bounded by the
actual entries. Each of the at most two following $Ml$ steps retains
at least an eighth of the smaller mass before recentering. The
subtractions are $O(R^2t_0)$.
Take $D>3+(K_0+3)\ln4$ throughout, so even the factor $R^2$ above is harmless.

All retained outputs are below one, hence ties. At the minimizing
output both rows read only the minimum, since a quarter of either
positive centered input exceeds the new minimum. Thus both event infima vanish and
the live continuation probabilities equal the residual entries.
The distance below $1/16$ and the quarter grid force exact equality
to the specified vertices.
Take $u,v$ to be the outermost endpoints of retained edges. Between
consecutive such endpoints there are at most $K_0\ln R+2$ steps. The additional trims lie outside this interval.
Trace the later minimum backwards through this gap. A positive
entry in either row of a tie reads a shared value at most four times
the output, since $pJ,qJ\le J'$. All reached outputs are below one
and hence ties. At the earlier endpoint only its unique minimum
can be reached, since $4^{K_0\ln R+2}O(R^2t_0)=o(R^Dt_0)$.
Both rows therefore propagate a common input pair unchanged through
this dependency set. This proves the formal copying assertion,
including gaps. Since only $O(\ln R)$ steps were removed, the
outermost endpoints have the stated locations. \done

Two significant dates $m<n$ are either within $K\ln R$ of one
another or separated by at least $\lambda R-K\ln R$, for one
fixed $K$. Indeed if the two paths overlap by more than the sum of
their exceptional counts plus two, a common cyclic test date gives
$n-m=O(\ln R)$ by comparing the two estimates for the same $X_i$.
Otherwise the path lengths give the second alternative.

\begin{theorem}[Localization with logarithmic overhead]\label{th:short8}
There are constants $C_1,C_2>0$ such that for large $R$,
\[
 A_{\le\lfloor\lambda R+C_1\ln R\rfloor}(R)
 \ge (1-C_2\ln R/R)A_3(R).
\]
\end{theorem}
\proof
Fix $K_0,D,H$ in that order. They determine the product
exponents $B,B'$ below. Choose $F_{\rm rep}$ next and $C_1$ last.
By Theorem~\ref{th:linear} with $L=\lceil R^2\rceil$ and
$d=\lceil3R/c\rceil$, choose a maximizing affine word up to length
$L$ with terminal excess at least $(1-O(1/R))T A_3(R)$.
Here $2^{-d}=o(t_0/R)$ and $T>R$. Insignificant increases sum to
at most $Tt_0/R^2=O(T A_3(R)/R)$. Starting at the earliest
unassigned significant date, group all significant dates within
$K\ln R$ after it and repeat. The first start and successive
spacings are at least $\lambda R-O(\ln R)$.
The number of groups is at most $T/(\lambda R-O(\ln R))$.
The total of all increases is at least the terminal excess. Thus
some group ending at $n$ contributes at least
\[
 (\lambda R-O(\ln R))A_3(R).
\]
Its first date is later than $u$ in Lemma~\ref{lem:core8}.
We show that the excess $\Omega_n-\Omega_u$ can be recovered
up to $O(t_0/R)$.

Replay the word from zero at $w=\max(0,u-\lceil F_{\rm rep}\ln R\rceil)$
through $n$, initially allowing formal negative ties. If $w=0$
there is nothing to estimate. Otherwise denote original minus replay
by $(dJ,dS)$. Each difference update is triangular, with stochastic
diagonal matrices (shared rows $p$ on ties and $q$ on units, split
rows $p$), and lower block $p-q$ on ties and zero on units.
Both diagonals contract span by $1/2$. The lower block kills constants
and has bounded span norm. Consequently at $u$ both difference
spans are $O((1+F_{\rm rep}\ln R)2^{-F_{\rm rep}\ln R})$ by summing over the possible
single lower-block position. The replay pair at the original minimum
at $u$ is exactly zero. Indeed its original shared value is $O(R^2t_0)$
and tracing back at most $\lceil F_{\rm rep}\ln R\rceil$ dates in both rows
cannot reach a unit, for any fixed $F_{\rm rep}$.

On every subinterval of $[u,v]$ of length $l$, either diagonal
product has span norm at most $R^B\omega^l$ for a fixed $B$
independent of $F_{\rm rep}$. On one exact run subtract the reference
coordinate. Complete aligned turns act by $M$ in \eqref{eq:cycle},
whose powers have norm $O(\sigma^k)$ at exponent $k$. Partial
turns cost a constant. Multiply these estimates over $O(\ln R)$
runs, using norm at most one on the $O(\ln R)$ omitted dates.
Summing again over a single lower-block position gives a bound
$R^{B'}t_0$ for the pair on spans from $u$ to $v$, since
$v-u=\lambda R+O(\ln R)$. Choose $F_{\rm rep}$ so large that the resulting
spans at $v$ are at most $t_0/R^4$, possible since
$2^{-F_{\rm rep}\ln R}=R^{-F_{\rm rep}\ln2}$.

By the copying assertion the differences at $v$ equal the original
minimum pair at $u$ plus errors of sup norm at most $t_0/R^4$.
Common pairs propagate unchanged even across units in the difference
recursion. The remaining $O(\ln R)$ steps amplify sup errors by at
most $O(1+\ln R)$ by stochasticity and triangularity. Hence at the
coordinate setting the record at $n$,
\[
 dS-RdJ\le\Omega_u+O(t_0/R).
\]
Indeed, writing $i_u$ for the copied minimum at $u$, the constant
part of this difference is
$S_u(i_u)-RJ_u(i_u)\le\Omega_u$ and the residual error is at most
$O((1+R)(1+\ln R)t_0/R^4)$. At the original record coordinate
$i_n$, let hats denote the formal replay. Then
\[
 \widehat S(i_n)-R\widehat J(i_n)
 =\Omega_n-(dS(i_n)-RdJ(i_n))
 \ge\Omega_n-\Omega_u-O(t_0/R).
\]
No comparison of the two running records is required. Only now
repair negative ties as in Theorem~\ref{th:gridseven}. Each repair
keeps the entire shared trajectory and cannot decrease any later
split value. Thus the same lower bound holds for a physical
observation. Dividing by $n-w\le\lambda R+O(\ln R)$ and using
$t_0=O(R A_3(R))$ proves the claim. \done

\subsection{Recovering the full three-date update}
There are two distinct exactness claims. The trace first identifies
continuation probabilities. An exact turn also requires the correct
losses, or the split column will be wrong even when the shared column
agrees. We now eliminate those remaining discrepancies on a sufficiently
long late interval.

\begin{theorem}[Late aligned block]\label{th:phase8}
For each sufficiently large real $R$, take a repaired affine word
maximizing the excess per date under the cutoff of
Theorem~\ref{th:short8}. Its length and observed pair satisfy
\[
 T=\lambda R+O(\ln R),\qquad
 j=O(Rt_0),\qquad
 (1-O(\ln R/R))A_3(R)\le (s-Rj)/T\le A_3(R).
\]
In successive sorted coordinates it contains $h\ge a_0R/(\ln R)^2$
consecutive turns of \eqref{eq:cycle}, with zero reference pair,
for a constant $a_0>0$. At most
$W_R=\lfloor R/(2c\ln4)\rfloor$ dates follow this block, and the
entire suffix relevant to the observation consists of homogeneous
ties.
\end{theorem}

\proof By the cutoff and \eqref{eq:repaired}, $R<T=O(R)$, and
$j\le T A_3(R-1)=O(Rt_0)$. The excess bound follows from
Theorem~\ref{th:short8} and physical realization. In particular
$s-Rj\ge c_0t_0$ for some fixed $c_0>0$. At least one record
increase is significant, since otherwise their sum would be
$O(t_0/R)$. Choose any such date $n$.
Lemma~\ref{lem:core8} gives $n\ge\lambda R-O(\ln R)$, so that
$T=\lambda R+O(\ln R)$, $u=O(\ln R)$ and $T-v=O(\ln R)$.

A positive shared value at date $u$ is at least $4^{-u}$ by
induction on units and ties. Thus the minimum there, bounded by
$j$, is zero. The split value there is zero by $S_u\le uJ_u$.
By copying, the minimum at $v$ is also zero, and monotonicity
makes it zero throughout $[u,v]$.

\topic{Losses on the exact continuation edges.}
The runs from Lemma~\ref{lem:core8} have the correct continuation
matrices but could still have deficient bonuses. After omitting the
first three edges of each run one has $\min(Y,X-Y)\ge c_1 X$ on
the inputs, for a uniform $c_1>0$. Indeed the two live masses are
in decreasing order. On $HM$ the new smaller mass is $(X+Y)/4$
and the difference is $(X-Y)/4$. On $Ml$ they are $Y/4$ and
$X/4$, respectively. Every three consecutive edges include both
types, and the larger mass never increases. More explicitly,
$HM$ makes the smaller mass at least a quarter of the old
larger mass. Each subsequent $Ml$ retains a quarter of that
smaller mass. Meanwhile $Ml$ resets the difference to a quarter
of the old larger mass and $HM$ retains a quarter of the difference.
Thus $c_1=4^{-3}$ works for all three starting phases.
For live entries $(a,b)/4$ and $(r,s')/4$ in the two rows
of a tie, the deficit from the bonus $X/4$, multiplied by four, is
\[
 (1+r-a)(X-Y)+(1+r+s'-a-b)Y .
\]
Both coefficients are nonnegative integers by the two event
constraints. This formula applies to $(a,b)=(2,0),(1,1)$. For
$(a,b)=(0,1)$ the fourfold deficit from $Y/4$ is $rX+s'Y$.
Thus a deficient bonus costs at least $\min(Y,X-Y)/4$. If there is
no deficit, all the coefficients in the corresponding gap formula
vanish and the bonus is exact as a linear map.

Consider a deficient retained edge with output test at slope $L$.
There is no displacement of the minimum on this edge, so the zero
endpoint can always be chosen. We take the trivial decomposition at
each actual vertex. Thus the pullback is a single cycle identity. The rank on both sides
is three. The output numerator is positive and loses at least $c_2 X$
against the exact identity for a constant $c_2>0$, since both test
weights are bounded below. Deducting the record increase only adds
to this loss. Hence, in backward order,
\[
 Z_{\rm in}\ \ge\ Z_{\rm out}+c_2 X/\psi(L).
\]
To compare the added term with the current score, use
\eqref{eq:selmass} on the output. Its weighted mass is at most $X$,
and $\ln(1/q_{\rm out})=O(\ln R)$. Consequently
\[
 \psi(L)Z_{\rm out}
 \le c\,w_{\rm out}\ln(1/q_{\rm out})\le C X\ln R .
\]
Since the actual path has a single branch here and equal ranks,
\[
 \frac{W_{\rm in}}{W_{\rm out}}=\frac{Z_{\rm in}}{Z_{\rm out}}
 \ge1+\frac{c_2X}{\psi(L)Z_{\rm out}}
 \ge1+\frac{c_3}{\ln R},\qquad c_3=c_2/C>0 .
\]
The rank-weighted score never decreases in the backward direction on
the intervening steps. If $D_R$ counts the deficiencies, its initial
and final bounds give
\[
 1\ge c_4 R^{-2}(1+c_3/\ln R)^{D_R}
 \quad\Longrightarrow\quad D_R=O((\ln R)^2).
\]
 This relative estimate avoids any assumption that the
selected increase itself was a fixed fraction of $t_0$.

\topic{Selecting the terminal window.}
Apart from $O((\ln R)^2)$ dates the entire word is now covered by
$O((\ln R)^2)$ exact pieces. Intersect them with the last $W_R$
dates. They fit since $1/\sigma<4^6$, so $\ell<6\ln4$ and
$1/(2c\ln4)<\lambda$. Each surviving piece is a segment of the
exact chronological cycle. Trim to the first $HM$ and end after
the last completed $HM,Ml,Ml$ triplet. This discards at most four
dates per piece, including pieces too short to have a full turn.
Each kept date retains both its continuation and its exact bonus. At least
$W_R/2$ dates remain for large $R$, giving the claimed block.
Choose $C_0$ with $j\le C_0 Rt_0$. At most $W_R$ dates follow this block. Tracing from the observation
through either row bounds every reached shared value by
$4^{W_R}j\le C_0 R\exp(-R/(2c))<1$. No reached output is a unit.
The relevant maps are therefore homogeneous ties, and the suffix
commutes with $(J,S)\mapsto(J,S+bJ)$ for any scalar $b$ on the
required outputs. The corresponding linear map has sup norm
$O(1+T)$ by stochasticity and triangularity. \done

\clearpage
\section{Bounding the two ends of a schedule}\label{sec:support}
\guide{After the repeated block has been located, two choices remain.
Which input should be prepared before it? Which continuation should
follow it? We reduce the two questions to a single list of inequalities,
proved here and in Appendix~\ref{sec:witness}.}

We prove \eqref{eq:halves13}. A preparation starts from zero, keeps a
pure zero reference and has two live outputs on each date. Its
quarter-grid updates are units $(1+qJ,1+pS)$ or ties
$(pJ,pS+(p-q)J)$ with $(p-q)J\ge0$. Each row has at most half its
mass outside the reference, so different outputs are compatible.
For a terminal word we allow all three states, using only ties,
with either sign of the bonus. Both classes use quarter-grid rows obeying \eqref{eq:caps}. The argument takes suprema over finite words,
including the empty word. Bounds for a fixed linear reading then
extend to closures by continuity.

\subsection{Four coordinates and two readings}

For $Z=(x,y;u,v')$ put the terminal input rows in the order
$(0,0),(y,v'),(x,u)$, giving shared and split values respectively.
Write $V_Z(L)$ for the supremum of $S-LJ$ over terminal words
and choices of the final coordinate. Test a prepared pair
$D=(J_1,J_2;S_1,S_2)$ instead by
\[
 B_Z(D)=yJ_1+(x-y)J_2,\qquad
 A_Z(D)=yS_1+(x-y)S_2+v'J_1+(u-v')J_2.
\]
Let $W_Z(L)$ be the supremum of $A_Z-LB_Z$ over preparations.

The same $Z$ thus has two uses. In a terminal word it supplies the
initial state values. In a preparation it supplies weights and prices.
Indeed, for $0<y<x$, put $\xi_1=v'/y$ and $\xi_2=(u-v')/(x-y)$. Then
\[
 A_Z-LB_Z=y\{S_1-(L-\xi_1)J_1\}
              +(x-y)\{S_2-(L-\xi_2)J_2\}.
\]
The two terms are ordinary excesses at different prices. This is why
one must prove the bound simultaneously at every real price. At stage
$n$ of the induction both suprema are restricted to at most $n$ dates.
Each time a boundary date is removed, we may change the price and the
label, but the remaining word has at most $n-1$ dates.

Set $B_0=4\sigma q_*/3$ and $A_0=1+\Gamma+r_*$. For the 75
inputs specified below we prove by induction on the allowed length
that, at every real price $L$,
\begin{equation}\label{eq:joint13}
 V_Z(L)\le q_*F(r_*-L),\qquad
 W_Z(L)\le B_0F(A_0-L).
\end{equation}

At $Z=e$ the first inequality gives the terminal part of
\eqref{eq:halves13}, by setting $L=r_*-t$. For the preparation
part take $E_H=H_0 e$. If $\mathcal P D=pe+\pi f$, direct
multiplication gives
\[
 B_{E_H}(D)=\theta p,\qquad A_{E_H}(D)=\theta(\pi+\delta p),
 \qquad
 \theta=\frac{7\sqrt{17}-17}{32},\quad
 \delta=\frac14+\frac{7\sqrt{17}}{68}.
\]
These linear identities can be checked on the four basis vectors.
Since $\theta p_*=B_0$ and $l_*+\delta=A_0$, the second bound
at $L=A_0-t$ proves the required inequality before division by $p$.

\subsection{Reading a preparation backwards}

\begin{lemma}[Preparation choices]\label{lem:prep9}
For a fixed preceding input, write $U_D(z)=\max_j(S_j-zJ_j)$,
including the reference. The best output $S'-rJ'$ at price $r\ge0$
equals
\[
 (1-r)_++\tfrac14 U_D(r)+\tfrac14 U_D((r-1)_+).
\]
For every prepared coordinate and every $z\le4$, $S-zJ\le U(z)$,
where
\[
 U(z)=
 \begin{cases}
 2-2z & z\le0,\\
 3^{-j}(2-4(z-j)/3) &j\le z\le j+1,\quad j=0,1,2,3 .
 \end{cases}
\]
\end{lemma}

\proof The live row mass bound gives $0\le J,S\le2$ by
induction, since the bonus is at most $1/2$ whenever $J\le2$.
At fixed rows the unit value minus the formal tie value is
$(1-r)(1-(p-q)J)$. Thus for an upper bound take the unit at
$r<1$ and the tie otherwise. In either case a quarter common
to $p$ and $q$ contributes at most $U_D(r)/4$. Among at most
two live quarters of $p$, at most one is unmatched in $q$.
It contributes at most $U_D((r-1)_+)/4$, which also bounds a
second matched quarter. Additional quarters of $q$ have
nonpositive contributions. Use one matched quarter at a first
maximizer and one unmatched quarter at the second, replacing it
in $q$ by the reference. Fill both rows with the reference.
This attains the bound with a nonnegative bonus.

For $z\le0$ the coordinate estimate follows from $0\le J,S\le2$.
For $0\le z\le1$ use
$1-z+(U(z)+U(0))/4=U(z)$, and for $1\le z\le4$ use
$U(z-1)=3U(z)$. The recursion proves the estimate from zero.
\done

\subsection{Reading a terminal word forwards}

For a fixed real price $r$ set $E=S-rJ$. On one terminal date
\[
 J'=PJ,\qquad E'=PE+(P-Q)J .
\]
Consider the largest possible final coordinate of $E$.
Adding a constant to $J$ while holding $E$ fixed does not change
this objective. Center and order the current masses as $(X,Y,0)$,
$X\ge Y\ge0$.

\begin{lemma}[Two choices per row]\label{lem:twochoice9}
At every positive length there is a maximizing word whose first date
uses the following rule. Put $B$ at a state maximizing the current
$E$, and $C$ at a state minimizing $J$. For each output choose $i,j$
independently and use
\[
 p=(2\delta_B+\delta_i+\delta_j)/4,\qquad
 q=(2\delta_B+\delta_C+\delta_j)/4 .
\]
Here $\delta$ denotes a point mass. For a row with positive
continuation weight $w$ and mass coefficient $h$, take $i,j$
maximizing $E+(1+t)J$ and $E+tJ$ respectively, where $t=h/w$.
\end{lemma}

\proof A fixed suffix has scalar objective $w^\top E'+h^\top J'$
with $w$ a probability vector and $\sum h_i=0$, by preservation
of common shifts. For $w_i=0$ its mass coefficient is nonpositive,
by induction backwards using
$w\mapsto P^\top w$, $h\mapsto P^\top h+(P-Q)^\top w$.
Subtract $\max E$ from $E$, so all entries are nonpositive.
Subtract the same vector of column minima from every row in $P,Q$
and multiply the remainders by four. The resulting rows $p_0,q_0$
have entries in $\{0,1,2\}$, integer sum $m$ between zero and four,
and differ by at most one move of a single item. The common part
contributes at most zero after summation over outputs, since the
mass coefficients sum to zero.

Set $L(t)=\max_i(E_i+tJ_i)$. We claim that for every row
\[
 p_0 E+t p_0 J+(p_0-q_0)J
 \le L(1+t)+L(t)+t b
\]
for a single number $b$ for the entire date.
If $m=0$ use $b=-2J_B$, and if $m=1$ use $b=-J_B$ by comparing
the sole item with $L(1+t)$.
For $2\le m\le4$ take $b=(m-2)Y$. Regard $p_0$ as a multiset.
Its lowest item has mass $z$. Then $q_0J\ge b+z$.
Indeed for $z=0$ this follows from the capacity of two per column.
If the lowest column is absent, $q_0$ has at most one item there.
This suffices when $z=Y$, and for all items at the top one has
$m=2$ and at least one such item remains. Break ties by column
order throughout this argument.

Choose two items $i,j$ of $p_0$, with $J_i\ge J_j$. Their $E$
entries sum to at least $p_0E$. For $t\ge0$ choose the two highest.
The discarded items have mass at most $b$ in total and
$(p_0-q_0)J\le J_i$. For $-1\le t\le0$ choose the highest and
lowest. At $t=0$ the same bonus estimate works. At $t=-1$ use
$q_0J\ge b+J_j$. The comparison with
$E_i+E_j+(1+t)J_i+tJ_j+tb$ interpolates by affinity.
For $t\le-1$ choose the two lowest. The estimate at $-1$ still
holds and the discarded mass is at least $b$. This proves the claim.

Multiply by the row weight and sum. The $b$ term cancels, and
for $w\downarrow0$ at fixed $h\le0$ we have
$w L(h/w+a)\to\max_i hJ_i=0$ for $a=0,1$. The displayed menus
attain the resulting upper bound, choosing both items at $C$ at
zero weight. They meet both caps since half their mass is common.
A maximizing word exists because the alphabet is finite.
Replacing only its first date against the fixed suffix proves
the assertion. \done

\topic{An upper bound after a departure.}
Given $J,E$ put $m=\min J$ and
\[
 f(t)=\max_i\{E_i+t(J_i-m)\},\qquad
 \mathcal H(f)=\sum_{n=0}^\infty\frac{2}{3^{n+1}}f(n).
\]
The sum converges absolutely since $f$ grows at most linearly.
\begin{proposition}[Terminal support bound]\label{prop:harvest9}
After any finite number of terminal tie updates,
$\max E$ is at most the initial value of $\mathcal H(f)$.
\end{proposition}
\proof Let $r$ be the continuation row giving the next minimum and
write $X=J-m$. At an output with rows $p,q$ the new support line is
\[
 pE+(p-q)X+t(p-r)X.
\]
The positive parts of the two row differences are submeasures of
$p$ of masses at most $1/4$ and $1/2$, respectively. Enlarge each
inside $p$ to the indicated mass, which can only increase the
estimate for $t\ge0$. Split the two enlarged submeasures into their
common part of mass $d\le1/4$ and their disjoint remainders. The
remaining part of $p$ has mass $1/4+d$. The line is bounded by
\[
 (1/4+d)f(0)+(1/4-d)f(1)+(1/2-d)f(t)+df(t+1).
\]
Convexity makes this nondecreasing in $d$. Thus the next function
satisfies
\[
 f'(t)\le (Lf)(t)=\tfrac12f(0)+\tfrac14 f(t)+\tfrac14 f(t+1).
\]
The weights $\beta_n=2/3^{n+1}$ in $\mathcal H$ sum to one.
They are chosen so that the coefficient of $f(0)$ is
$1/2+\beta_0/4=\beta_0$ and the coefficient of $f(n)$ for $n\ge1$
is $(\beta_n+\beta_{n-1})/4=\beta_n$. Thus summing gives
$\mathcal H(Lf)=\mathcal H(f)$. Since $f$ is nondecreasing, the bound
follows by iteration. \done

\subsection{The six common successors}\label{sec:common6}

For every input on the list, $0<y<x$ and
\[
 \xi_1=v'/y>\xi_2=(u-v')/(x-y),\qquad
 \delta=\xi_1-\xi_2\ne 1 .
\]
The prefix reconstruction in \texttt{v1.5/arithmetic/independent.py}
checks these inequalities. A separate rational enclosure in
\texttt{tests/check75.py} places the minima of $y,x-y,\delta,|\delta-1|$,
respectively, strictly between each number below and that number
plus $10^{-12}$.
\[
 0.013292382823,\quad 0.094683046870,\quad
 0.553169531295,\quad 0.038240781368 .
\]
The following five pairs are in increasing order of mass,
using exactly one of the two alternatives in the middle.
\begin{equation}\label{eq:resVerts}
\begin{gathered}
 O=(0,0),\qquad l=(y,v'+y)/4,\qquad
 \begin{cases}
 L=(2y,2v'+y)/4 & \delta>1,\\
 h=(x,u+x)/4 & \delta<1,
 \end{cases}\\
 M=(x+y,u+v'+x)/4,\qquad H=(2x,2u+x)/4 .
\end{gathered}
\end{equation}
Here letters name vertices, with $L$ distinct from a price.
A terminal first date can be taken to select three of these pairs
and add the same half of one input row to each. To see this,
use Lemma~\ref{lem:twochoice9} at the first date only. Without
the common half, the two independent choices maximize the sum
of the original support functions at slopes differing by one,
divided by four. In the $(J,S)$ plane the possible maximizing
pairs are vertices on the upper boundary of this sum.
As the coefficient of $J$ increases, the original maximizer moves
from $O$ to $(y,v')$ to $(x,u)$ at $-\xi_1,-\xi_2$.
For the choice with a bonus those two thresholds move down by
one. Sorting all four thresholds gives \eqref{eq:resVerts}.
The price in $E=S-rJ$ translates the thresholds together.
At a tie choose a vertex. A zero continuation weight allows the
leftmost vertex.

One can assume three distinct vertices. Replace redundant copies
with unused vertices and retain one copy of each original row.
A later word can reproduce the old continuation by merging the
columns for the redundant copies into those retained, preserving
the grid and contracting both variations. At length zero simply
read a retained row. Any common half and independent residual
choices satisfy both caps by the formula in
Lemma~\ref{lem:twochoice9}. There are six ways to retain $O$
with zero common row, choosing two of the four positive vertices.
We call these successors anchored and record the larger vertex
first. The remaining $3\binom53-6=24$ possibilities are departures.

\topic{Preparation at high prices.}
Write $a_1=y$, $a_2=x-y$ and $r_i=L-\xi_i$ in the test
$A_Z-LB_Z$. If $r_1\ge1$, Lemma~\ref{lem:prep9} has no direct
reward. Each parent gives children of weight $a_i/4$ at
$r_i-1$ and $r_i$. Sort the four children by increasing
price $z$. Take prefix sums of their weights $w$ and
$w(L-z)$. The four nonempty prefix sums are exactly the
positive vertices in \eqref{eq:resVerts}. Indeed the increments
are $(a_i,a_i(\xi_i+1))/4$ and $(a_i,a_i\xi_i)/4$ in decreasing
order of the second component divided by the first.

On the fixed preceding board, if states $i,j$ maximize at $z<z'$
respectively, then adding their two inequalities gives
$(z'-z)(J_i-J_j)\ge0$. Take the same representative for identical
lines and choose the reference whenever the maximum is zero.
The other choices form at most two consecutive groups of children,
in decreasing order of the chosen masses, followed by the reference.
The endpoints of two groups determine an anchored successor
$Z'$. The shorter prefix supplies its smaller vertex and the longer
its larger vertex. Their difference gives the weights of the
second group. Hence the resulting score is $A_{Z'}-LB_{Z'}$
on the reordered preceding board. With one group choose any anchored
successor containing its endpoint. Use the chosen live input in
slot one of the preceding board and use the reference in slot two
if the endpoint is the smaller vertex. Otherwise use the chosen
input in both slots. With no group the score is zero.

\topic{Admissible comparisons.}
Assume the two bounds through length $k$ and consider a successor
with at most $k$ dates left to evaluate. On both sides one can take convex averages of inputs satisfying
the required shorter-length bound. Both objectives are linear
for each fixed word. For the terminal bound, replacing either
live row by any of the three input rows, keeping the zero row, is allowed by merging
columns of both menus on the next date. This also works for
length zero. Decreasing either split component is valid by
nonnegativity of the shared continuation weights.

For the preparation comparison, order the \emph{preceding}
inputs so that $J_1\ge J_2$ after the bin choice. Only now
are the coefficients of $u,v'$ both nonnegative, namely
$J_2,J_1-J_2$. In particular, decreasing the two split entries
by $a,b\ge0$ changes the reading by
$-aJ_2-b(J_1-J_2)\le0$. This sign need not hold on an unsorted
input. For example, with $J_1=0$ and $J_2=1$, decreasing $v'$ by
$\varepsilon$ increases the reading by $\varepsilon$. This explains
why we order the inputs only after their groups have been chosen.
On the ordered pair the allowed selections
of the mass pair, with its corresponding split entries, are
\[
 (x,y),\ (x,0),\ (x,x),\ (y,0),\ (y,y),\ (0,0).
\]
These act respectively on
$(D_1,D_2),(D_2,D_2),(D_1,D_1),(D_2,0),(D_1,0),(0,0)$,
where $D_i=(J_i,S_i)$. Such copies are allowed at the same
length by duplicating menus or copying the reference. This uses
the induction hypothesis on all preparations, including both
orders of the current outputs. Imposing that order throughout
the induction would require a separate justification.

Write $\mathcal T_{m,d}Z=m(x,y;u+dx,v'+dy)$. Both support readings
transform as $m$ times the original reading at $L-d$. Each
$\mathcal T_{\sigma^h,h\Gamma}$ preserves the bound exactly. One
$\mathcal T_{\alpha,\Delta}$ is allowed by \eqref{eq:comp13}.

For the remaining transformations use \eqref{eq:samecap} with
$(A,D)=(q_*,r_*)$ on terminal words and $(B_0,A_0)$ on
preparations. All their sources are in the finite list below. In particular, each use of the
estimate $H(L)\le A F(D-L)$ concerns a word that has already
lost one date. A row copy or a change of price retains that
shorter length. In detail, the induction hypothesis at length
$k$ holds jointly for all 75 labels and all prices. A successor
of a word of length $k+1$ is evaluated on at most $k$ dates.
For each certificate column the shorter reading is taken at its own
shifted price, still at length at most $k$. After bounding each
column, restoring the scale and taking the convex combination
leaves a bound for the original reading. The 26 tests in
Appendix~\ref{sec:invariant} enter the block selection separately. No
identification of those tests with these 75 states is assumed.
This is why the exponential comparison in
\eqref{eq:sandwich} needs to be proved only for the scalar
function $F$.

\clearpage
\section{Finite certificates and boundary cases}\label{sec:witness}
\guide{A certificate shows how to bound one new reading by readings on
shorter words. We first work out a single transition, then describe
how the full list closes and what must be checked when a transition
cannot be used.}

\subsection{How to read a transition}
Write $w=\sqrt{17}$ for this example. Start with the label
\texttt{E}, whose four entries from Section~\ref{sec:blocks} are
\[
 e=\left(1,\frac{w-3}{4}\,;\,\frac{2w-10}{17},\frac{w-1}{17}\right).
\]
Then $\xi_1=(7+w)/17$, $\xi_2=-(23+w)/68$ and
$\delta=(51+5w)/68>1$. The four positive vertices in
\eqref{eq:resVerts} are therefore $l,L,M,H$. Keep $O,M,H$.
Writing the larger first gives the instruction $HM$ and the new input
\[
 H_0e=\left(\frac12,\frac{1+w}{16}\,;\,
                 \frac{4w-3}{68},\frac{6+3w}{68}\right).
\]
Its leading mass $1/2$ already lies in the normalization interval below.
The new label is \texttt{EHM}. Its certificate needs just that label
with coefficient one. Without intermediate normalization, two further $Ml$ steps give
$L_0^2H_0e=\sigma(e+\Gamma f)$. In the actual list the first $Ml$
reduces the top mass to $(9+w)/64<\sqrt\sigma$, so we apply
$\mathcal T_{1/\sigma,-\Gamma}$. This commutes with the last $Ml$
and returns us to label \texttt{E}. The induction has removed three dates, so this return
makes no circular appeal to the inequality being proved.

\subsection{The 75 inputs and 450 transitions}

Normalize by integer turns to put the top mass in
$[\sqrt\sigma,1/\sqrt\sigma]$, leaving an endpoint unchanged.
Put $E=e$. Each successive two-letter instruction means the corresponding
anchored choice followed by normalization. Let $I_1$ be $E$
after $Ml$, $I_2$ be $E$ after $HM,Ml$, and $J(Z)$ denote
the shared column of $Z$. Put $Y_1=\mathcal T_{\alpha,\Delta}E$,
$Y_2=\mathcal P I_2$. Start from four inputs
\[
 E,\quad Y_1+(0,(J(I_1)-J(Y_1))/50),\quad Y_2,\quad
 Y_2+(0,3(J(I_2)-J(Y_2))/1000).
\]
Here the zero in a correction is a two-component shared column.
The two perturbations retain the direction of the split correction
when a long turn block approaches the projection. They are auxiliary
inputs. Their validity rests on the following finite induction,
which does not require physical attainment of the perturbations.

The four inputs have labels \texttt{E,B,P,D}, respectively.
Append instructions in chronological order. The 75 labels
are all prefixes of the following list, ending after the initial
letter or after any complete two-letter instruction.
\begin{center}\small\ttfamily
\begin{tabular}{@{}lll@{}}
BHMHlHlHl & EHMHlHlHl & EMlHMHlHlHl\\
BHMML & EHMML & EMlHMML\\
BHMMlHlHlHlHl & EHMMlHMMlHlHlHl & EMlHMMlHlHlHl\\
BHMMlML & EHMMlHMMlMlHMMlHlHlHl & EMlHMMlML\\
BHl & EHMMlHMMlMlHlHl & EMlHl\\
DHMMlHlHlHl & EHMMlHlHlHl & PHMMlHM\\
DHlHlHl & EHMMlML & PHMMlHlHlHl\\
EHMHL & EHlHlHl & PHMMlML\\
EHMHM & EML & PHlHlHl\\
\end{tabular}
\end{center}
The labels are case sensitive. In particular $E_H$ has label \texttt{EHM}. For each input take its six anchored
successors. The certificate for each successor supplies at most
five columns. An ordinary column is $(x,y,u,v',1)^\top$ after a
permitted transformation and row selection. Its source is one
of the 75 inputs. The transformation uses integer turns and at most
one insertion, or a scale and shift satisfying the loss condition
of \eqref{eq:samecap}. The origin has last entry one. Two further
columns are the negatives of the third and fourth coordinate
vectors, with last entry zero. The target is the normalized
successor with a one appended.

A certificate uses \texttt{A} columns for the first kind of
transformation and \texttt{P} columns for a discounted one.
The ordered pair of row indices $(i,j)$, $0\le j\le i\le2$,
selects the larger and smaller outputs from the increasing list
of three rows. For each target a nonnegative linear combination of its listed
columns equals it. The last entry makes the combination of ordinary
columns and the origin convex. The two negative columns can only
decrease split coordinates. The weights in \texttt{witnesses.json}
are checked over $\mathrm Q(\sqrt{17})$ in \texttt{independent.py},
including the generation of all inputs and successors.
All $75\cdot6=450$ comparisons hold. Of these, 311 use a
transformation covered by \eqref{eq:samecap} and 344 use an
insertion. These counts overlap.

There are 57 distinct triples of source label, scale and shift
in the loss comparisons. Their eight source labels are
\texttt{E}, \texttt{EMl}, \texttt{EHl}, \texttt{EHM},
\texttt{EHlHl}, \texttt{EHMMl}, \texttt{EHMMlHl} and
\texttt{EHMMlHlHl}.
Each occurs in the 75-state table itself. For the fourteen rational
pairs $(m,d)$ put $z=|m-1|/(m+1)$. The odd series for $|\ln m|$
through degree 129 has remainder bounded by
$2z^{131}/(131(1-z^2))$. With $0.82892<c<0.82893$ these bounds
give $d+c\ln m<-0.031441$ in all fourteen cases. Thus every
comparison uses the same shorter-length hypothesis. Inverting
the integer normalization of the target preserves the bound.

It remains to check precisely the cases that do not pass to
a shorter word by one of these comparisons. For either side,
at a fixed length the support is convex in $L$, and the target
is affine between translated nodes. A bound at all these nodes
suffices, even if the description used to prove it changes at
adjacent endpoints.

\subsection{Two boundary calculations}
Preparation can pay an immediate reward at low prices. A terminal
choice can leave the six anchored cases. Neither event is covered
by simply iterating an anchored transition. The two calculations
below supply the additional bounds. The 26 terminal cases consist
of 24 departures and two empty readings. They are distinct from the
26 record tests of Appendix~\ref{sec:invariant}.

\topic{Preparation at low prices.}
Take $L=A_0+n\Gamma-t$ at the thirteen nodes $t=t_i'$ of $F$,
with $n$ integral. The target is $B_0\sigma^nF(t)$. An empty
preparation is zero. If $r_1\ge1$ use the shorter-word comparison
already proved. Otherwise use the coordinate bound $U$
of Lemma~\ref{lem:prep9}. First compare
$a_1U(r_1)+a_2U(r_2)$ to the target. All prices so tested are
at most four. When this comparison fails the certificate checks
$r_1\ge0$, hence $0\le r_1<r_2$ in every refined case.
In particular the shifted low price $r=r_1$ is nonnegative before
the truncation of $r-1$. Lemma~\ref{lem:prep9} gives direct reward
$\sum_i a_i(1-r_i)_+$ and four child weights $a_i/4$ at prices
$r_i,(r_i-1)_+$. Test every assignment of those children to
the two live inputs and reference. A live bin of weight $w$
and weighted mean price $z$ contributes at most $wU(z)$.
An empty bin and the reference contribute zero. There are $3^4=81$ assignments because each of the four children can go to either live input or to the reference.

At $n=5$ the lower price exceeds one even at $t=\Gamma$.
At $n=-5$ the higher price is negative even at zero. Each
further decrement multiplies the coordinate estimate by at most
$1+\Gamma$, while the target grows by $1/\sigma>1+\Gamma$.
On $-5\le n\le5$, \texttt{boundaries.py} checks
$75\cdot11\cdot13=10725$ cases. Of these 5906 pass to
the shorter length, 4743 pass the direct estimate strictly
and eight give equality. In the remaining 68 cases all
$68\cdot81=5508$ assignments give strict bounds. This proves
the preparation induction.

\topic{A terminal departure.}
For a fixed positive length and price, use the maximizing
first date of Lemma~\ref{lem:twochoice9} and the vertex argument
of Section~\ref{sec:common6}. Besides the six anchored choices
there are 24 first departures. Add half the chosen common
row to the selected three residual vertices and denote the
resulting rows in increasing mass order by $(X_i,S_i)$,
$0\le i\le2$. In every departure $X_0>0$.
Set $w=t-r_*+h\Gamma$ and test the objective $S+wJ$.
After multiplying the result by $\sigma^h$ the target
is $q_*F(t)$. By Proposition~\ref{prop:harvest9} the value
before multiplication is at most
\[
 \sum_{n\ge0}\frac{2}{3^{n+1}}
  \max_i\{S_i+wX_i+n(X_i-X_0)\}.
\]
Write $\Delta S_i=S_i-S_{i-1}$ and $\Delta X_i=X_i-X_{i-1}$ for $i=1,2$. Take $d_i'=\Delta S_i+w\Delta X_i$
and let $N_i$ be the first nonnegative integer with
$d_i'+N_i\Delta X_i\ge0$. Replacing each increment by its
positive part, then summing the two geometric tails, gives
\begin{equation}\label{eq:exit13}
 S_0+wX_0+\sum_{i=1}^2 3^{-N_i}
   \{d_i'+(N_i+1/2)\Delta X_i\}.
\end{equation}
This upper bound also works if the switches are out of order.
Centering removes any $X_0/2$ term. An empty word requires only
the two nonzero rows, tested separately with the sum omitted.

For clarity, the bound summed in \eqref{eq:exit13} is the
weighted sum over $n$ of
\[
 S_0+wX_0+\sum_{i=1}^2\pos{d_i'+n\Delta X_i}.
\]
This dominates the original maximum at every depth. As a function
of $w$ it is nondecreasing and has slopes at most
$X_0+\Delta X_1+\Delta X_2=X_2$. Its weighted sum $K(w)$
inherits both properties and satisfies $K(w)\ge S_2+wX_2$.
For an empty reading use its single row throughout.

The terminal price here is $L=r_*-t-h\Gamma$,
so these tests range over every translated node.
At $h=-8,t=\Gamma$ this sum is nonpositive. Decreasing $h$
or $t$ can only reduce it. At $h=6,t=0$ each row satisfies
$S_i+wX_i\ge\sigma\Gamma X_i/(1-\sigma)$. Thus for $w$ at
least this large,
\[
 \sigma K(w+\Gamma)\le\sigma K(w)+\sigma\Gamma X_2\le K(w).
\]
This proves the upper tail for the same expression tested on
the finite window. The endpoint conditions and all
$75\cdot26\cdot15\cdot13=380250$ comparisons on $-8\le h\le6$
are checked by \texttt{boundaries.py}. It evaluates the two
first-index expressions in \eqref{eq:exit13} and separately
sums the positive increments by depth up to the exact affine
tail, which begins when both increments are nonnegative.
The two evaluations agree throughout. The largest $N_i$ is 22.
There are eight equalities. This proves the terminal induction
for every finite length.

At length zero, preparation gives zero and the terminal test
includes both empty readings. At length $n+1$ each anchored
comparison uses only length $n$, and the other bounds are uniform
in length. Interpolation proves \eqref{eq:joint13} by induction.
Taking suprema and applying the two initial readings gives
\eqref{eq:halves13}. \done

\subsection{Reproducing the calculations}
The arithmetic supplement contains the input tables, witnesses and
verification programs. From its \texttt{anc/verification/} directory run
\texttt{python3 replay.py}. The script checks input digests, works in a
temporary copy and stops on a failed test. The following map uses
paths relative to \texttt{arithmetic/}.

\begin{center}\small
\begin{tabular}{@{}p{.27\linewidth}>{\raggedright\arraybackslash}p{.69\linewidth}@{}}
\toprule
Part of the proof & Calculation and entry point\\ \midrule
Cycle and envelope &
\texttt{tests/cycle\_check.py} evaluates the matrices.
\texttt{v1.3/center/verify.py} checks 6,084 line comparisons.\\[4pt]
Spectral estimate &
\texttt{tests/residual.py} checks the exact identities used to
control the smaller eigenvalue.\\[4pt]
Extrema &
\texttt{v1.3/center/extrema.py} compares rational bounds for the
heights, phases and discounts.\\[4pt]
Record tests &
\texttt{tests/verify\_atoms.py} checks the test inequalities.
\texttt{tests/verify\_rank.py} checks the equality graph.\\[4pt]
Transition certificates &
\texttt{v1.5/arithmetic/independent.py} reconstructs all 450
successors and tests three corruptions.\\[4pt]
Boundary calculations &
\texttt{v1.5/arithmetic/boundaries.py} checks 10,725 preparation
and 380,250 terminal cases.\\
\bottomrule
\end{tabular}
\end{center}

Successful execution verifies the stated finite comparisons for the
supplied inputs. The mathematical work that makes these checks sufficient
is the reduction to those inputs, the control of the infinite tails and
the induction on length. In particular a numerical sample of phases
could not establish the uniform error in Theorem~\ref{th:profiles}.
\end{document}